\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmone}{Theorem 1}
\newtheorem*{thmtwo}{Theorem 2}
\newtheorem*{corone}{Corollary 1}
\newtheorem*{thmthree}{Theorem 3}
\newtheorem*{thmfour}{Theorem 4}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}
\title[The Farey tree of staying cells]{The limit map of perpendicular beams in right triangles IV: the staying cells, generated and counted by one
Farey tree}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
We study one family of convex polygons in the square $(G, s) \in (0, 1)^2$. They are the first-return partitions $A(\theta)$ of
the Aaronson--Keane walk, stacked over all rotations, and they are also the staying cells of $T_G$, the limit of the perpendicular billiard in a right triangle whose acute
angle tends to $0$ inside a continued-fraction panel. We show that one
Farey tree generates them. On the staying zone $\{G > \frac12,\ s > 2G - 1\}$, a quarter of the square, they are the orbit of one
base cell under three projective maps, Ralston's renormalization rules read in the parameter. Distinct words give distinct cells,
indexed by the odd--odd Farey edges, with explicit closing times. On $\frac14 < G < \frac12$ the same tree, read through a
reflection, gives the staying cells there, and one more cell completes the list. On each fibre of the staying zone the number of
cells is infinite exactly at irrational parameters. Those of width greater than $\varepsilon$ number $(4/\pi^2 + o(1))\,L\log L$,
$L = \log(1/\varepsilon)$, in measure but not almost everywhere, and the constant $4/\pi^2$ is read off the mean count, a sum over
odd denominators. The cells of the staying zone correspond to the fractions in $(\frac12, 1)$ with odd denominator, their areas sum
to $\frac14$, and those closing after hit $\Lambda$ have area $(4/\pi^2)\log \Lambda/\Lambda + c_Z/\Lambda + o(1/\Lambda)$, with $c_Z$ in
closed form.
% s1164 referee C11 (user, option 1): T_G's formula dropped from the abstract (named in words); Theorem 4 added.
% s1163 (user): abstract re-cut to the object-led framing of Section 1 (both readings first; the counting half added); title
% 'the staying cells, generated and counted by one Farey tree' (user, option 1 of three).
% s1159 referee R20 (user, option 1): cut to the scope, the tree, the Farey indexing, the closing times, the reflection and the
% width law; areas, the AK restatement, the digit sum and the three parity classes stay in Section 1 and Section 2.
% s1158 referee R15 (user, option 1): the panel-group clause left the abstract (Prop. prop:group keeps it).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

% s1163 framing (user, option 1): object-led opening, the walk and the billiard readings at once (referee B4, B5);
% the counting laws get a displayed Theorem 3; the billiard relation moved after the results.
This paper is about one family of open convex polygons in the square $(G, s) \in (0, 1)^2$, drawn in Figure~\ref{fig:panel}. We
show that one Farey tree generates them, and we count them. The family has two readings, and the statements serve both.

\emph{Aaronson--Keane walks.} For a rotation number $\theta$, the Aaronson--Keane walk \cite{AK} of a start $u_0$ on the circle
$\R/\Z$ adds $-1$ or $+1$ at each point $u_0 + i\theta$ according as it lies in the lower or the upper half of the circle, and its
first-return partition $A(\theta)$ cuts the starts in $(\frac12, 1]$ by their orbit up to the first return of the sum to $0$
(Section~\ref{sec:tree}). On one rotation, Ralston's three renormalization rules \cite{Ral} generate $A(\theta)$
\cite[Lemma~2.1]{AK26}. Stack the partitions over all rotations: put $A(\{X\})$, in the start coordinate $v = 2(1 - u_0)$, on
the fibre $X > 1$, and read $X = 1/(2(1 - G))$ and $v = (s - 2G + 1)/(2 - 2G)$ in the square (\S2.1). The cells of all fibres
glue into the polygons of Figure~\ref{fig:panel} that lie in the \emph{staying zone}
\[ Z := \{\tfrac12 < G < 1,\ s > 2G - 1\}, \]
a quarter of the square by area.

\emph{The map $T_G$.} The map of $\Z \times \R$
\[ T_G(\mu, y) = (\mu', y'), \qquad \mu' = \mu + \sgn y, \quad y' = 2\langle y - \mu'G\rangle - y, \]
where $\langle z\rangle := z - \lfloor z + \frac12\rfloor$, with parameter $G \in (0, 1)$, is the limit of the perpendicular billiard in a right triangle as its acute
angle $\alpha$ tends to $0$ with $2\alpha/\pi = 1/(m + G)$, $m \to \infty$ \cite{FPC}. A \emph{launch} is a point $(0, s/2)$,
$s \in (0, 1)$, of the \emph{leg}, on the \emph{level} $\mu = 0$; its orbit \emph{closes} when it reaches the \emph{fold}, the set where
$T_G(\mu, y) = (-\mu - \sgn y, y)$ \cite{TGI}, and the closing launches with a common
itinerary form a \emph{cell}. Over the \emph{panel} $(G, s) \in (0, 1)^2$, written in the coordinates $(e, s)$, $e = 2G$, every
cell is an open convex polygon cut out by integer lines $s = Ae + c$ \cite[Prop.~0]{TGI}; we call the union of these polygons
the \emph{atlas} of $T_G$. A cell \emph{stays} if its orbit uses only the levels $0$, $1$ \cite[Def.~2.3]{TGI}.

\emph{One family.} The panel is the square, and its staying cells are the polygons above. On each pair of levels, a \emph{room},
$T_G$ is an Aaronson--Keane walk until it leaves the room \cite[Thm.~1]{TGII}; above $\frac12$ the staying cells are therefore the
stacked partitions, the cells of $A(\{X\})$ on the fibre of $G$ in the coordinate $v$ (Lemma~\ref{tree:zone}). Below $\frac12$
the same tree, read through a reflection, gives the staying cells, and one more cell completes the list (Theorem~2).

\subsection*{The tree}
On the staying zone, a single room, Ralston's rules become projective maps of the panel: the strip map $S$, which is $X \mapsto X + 1$ at
fixed $Y := X(1 - s)$; the map $R$, which carries the rule (R2); and $T = C \circ S$, where $C$ carries the rule (D) after (R2).
Each has an explicit cocycle in $s$ (Section~\ref{sec:tree}). The \emph{base cell} $B$ is the quadrilateral with vertices $(e, s) =
(1, 0), (\frac43, \frac13), (\frac32, 1), (\frac43, 1)$; it closes at hit $4$. In the coordinates $(X, v)$ of the staying zone
(\S2.1), $B$ is the parallelogram with vertices $(1, 0), (\frac32, 0), (2, 1), (\frac32, 1)$ and $S$ is the translation $X \mapsto X +
1$. We state the results in $(e, s)$, the chart of $T_G$, of the figures and of the companion papers, in which the window below
$\frac12$ is affine, and prove them in $(X, v)$, where $B$ is a parallelogram and $S$ a translation; the table after Lemma~\ref{tree:decomp} translates the pieces of the zone.

\begin{thmone}
% CLAIMS: [TG-ORBIT], [TG-FAREY], [TREE-ELL]
% s1158 referee R9 (user, option 1): the old Theorem 1(iv)-(v) are Theorem 2 below; Theorem 2.6 in Section 2 is unchanged.
\begin{enumerate}
\item The cells of the atlas inside the staying zone $Z$ are exactly the cells $W(B)$, $W$ in the free monoid on $S, R, T$, and
distinct words give distinct cells; so the cells form a ternary tree rooted at $B$.
\item The interval of $X - 1$ swept by $W(B)$ is $W((0, 1))$, and $W \mapsto W((0, 1))$ is a bijection onto the Farey edges
$(a/b, c/d) \subset (0, \infty)$ with $b, d$ odd.
\item The closing hit is $\ell(W(B)) = 2(\tau + p - 1)$, where $(\tau, p)$ is obtained from $(2, 1)$ by applying the letters of
$W$ as the maps $S(\tau, p) = (\tau, p + \tau - 1)$, $R(\tau, p) = (\tau + 2p, p)$, $T(\tau, p) = (\tau + 2p, \tau + p)$.
\end{enumerate}
\end{thmone}

% s1161 referee B5 (user, option 1): Theorem 1 in the walk's coordinates, unnumbered (R5's reason for (e, s) lapsed with R9).
In the walk's coordinates Theorem~1 makes no reference to $T_G$ (Lemma~\ref{tree:zone} identifies the two). Stack, as above, the partitions
$A(\hat\theta)$, $\hat\theta > 0$, of the starts $v = 2(1 - u_0) \in [0, 1)$ of the Aaronson--Keane walk in the half-strip $\{(\hat\theta,
v)\}$. Their cells glue into the polygons $W(B)$, where $B$ is the parallelogram with vertices $(0, 0)$, $(\frac12, 0)$, $(1, 1)$,
$(\frac12, 1)$ and $W$ runs over the words in Ralston's rules $S$, $R$, $T$, which act on $\hat\theta$ by \eqref{tree:mats}; distinct
words give distinct cells; the cell $W(B)$ sweeps the odd--odd Farey edge $W((0, 1))$ in $\hat\theta$; and on it the return time and
the lattice displacement are the $(\tau, p)$ of (iii). As a tree of maps it is classical: in $2G - 1$ the three rules are
Berggren's maps on primitive Pythagorean triples, the inverse branches of Romik's map \cite{Rom08} (Section~\ref{sec:tree}) --- a
coincidence of level-$2$ Farey arithmetic, not of the triangles.

Below $\frac12$ the same tree reappears, read through a reflection: the staying cells in $(\frac14, \frac12)$ are images of tree
cells or of two pieces of $B$, and the only other staying cell is one ladder cell.

\begin{thmtwo}
% CLAIMS: [TG-WINDOW], [STAY-ALL]
\begin{enumerate}
\item The staying cells contained in $\frac14 < G < \frac12$ are, under $J(e, s) := (2 - e, e - s)$, exactly the cells $USV(B)$
with $U \in \{R, T\}^*$ containing an odd number of $T$'s and $V$ any word, together with $W(F)$ for $W \in \{R, T\}^*$ containing an even number of
$T$'s and $W(F^*)$ for $W \in \{R, T\}^*$ containing an odd number, where $F := B \cap \{5e - 6 < s < 2 - e\}$ and $F^* := B
\cap \{2 - e < s < 5e - 6\}$. Each closes at hit $\ell(W(B)) + 2$.
\item Every other staying cell of the panel is the cell $L_1 = \{4G - 1 < s < 4G\}$, which closes at hit $2$.
\end{enumerate}
\end{thmtwo}

% s1164 referee C23 (direct: explanation): the reason for the parity of T's and for the two lines.
Below $\frac12$ the launches follow the same walk, read through $J$, and two more data ride along the rules: a window of starts and
an exit label, the side of the circle on which the walk's last point falls (Lemma~\ref{tree:window}). On $B$ they are the lines
$s = 2 - e$ and $s = 5e - 6$. The rule behind $R$ carries the window and the label to themselves, while $T$ adds a reflection that
exchanges each with its complement; so which of $B$, $F$, $F^*$ a word keeps is decided by the parity of its letters $T$.

So Theorems~1 and~2 list every staying cell of the
panel: among the launches below $\frac14$ only those of $L_1$ stay, and above $\frac12$ only the cells of $Z$, since every other launch climbs to level $2$
at its second step. Figure~\ref{fig:panel} draws them.

% s1162 referee B15(a) (user: do the B15 figure): keeper probes/s1162_tgIV_panel_fig.py (controls: the 28 staying cells of the exact
% atlas engine/tg_atlas on the whole panel with ell <= 20 are exactly the cells of Theorems 1-2 with ell <= 20, L_1 included;
% window parity reversed fires, 10 cells differ).
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig_panel.pdf}
\caption{Every staying cell of the panel, in $(G, s)$. Above $\frac12$, the tree cells $W(B)$ of Theorem~1 fill the staying zone
$Z = \{s > 2G - 1\}$; those with $|W| \le 4$ are drawn, shaded by length, and the deeper ones fill the pale part of $Z$. In the
window $\frac14 < G < \frac12$, the cells of Theorem~2(i) with $|W| \le 3$; deeper ones lie in the white part of the strip and
accumulate at $G = \frac14$ (Figure~\ref{fig:window}). The ladder cell $L_1$ of Theorem~2(ii) crosses $G = \frac14$. Every other
launch climbs to level $2$.}
\label{fig:panel}
\end{figure}

\begin{corone}
% CLAIMS: [TG-FIBRE-COUNT]
Let $\frac12 < G < 1$ and $\theta = \{X\} = [0; a_1, \dots, a_n]$, with convergents $p_k/q_k$, $p_{-1}/q_{-1} = 1/0$, $p_0/q_0 =
0/1$. The staying zone has exactly as many cells of positive width at $G$ as there are odd--odd Farey edges containing $\theta$
in their interior, namely $\sum_{0 \le k < n} [q_k \text{ odd}]\,\lceil a_{k+1}/2\rceil$ or $\lfloor a_{k+1}/2\rfloor$ according
as $q_{k-1}$ is odd or even. The count is infinite if and only if $G$ is irrational, and at $G = p/q$ infinitely many tree cells
end on the fibre if $q$ is even and none does if $q$ is odd.
\end{corone}

Theorems~1 and~2 are Theorem~\ref{thm:tree}, items (i)--(iii) and (iv)--(v), and Corollary~1 is Corollary~\ref{cor:fibrecount}. The formula of Corollary~1 can also be
read off from \cite[Prop.~2.2]{CDHK}, through Romik's map (Remark~\ref{tree:lawsrem}); what is new is that it counts cells of $T_G$.

\subsection*{Counting}
Corollary~1 makes the number of cells on a fibre infinite at almost every $G$. Truncated by width or by depth, the count becomes
finite and grows at a rate that does not depend on $G$, in measure but not almost everywhere, and its mean is a sum over odd
denominators. Let $N_\varepsilon(G)$ be the number of cells of $Z$ whose section at $G$ is longer than $\varepsilon$ in $s$,
$N_n(G)$ the number of cells $W(B)$ with $|W| \le n$ whose section at $G$ is a non-empty interval, $L := \log(1/\varepsilon)$,
and $H^*(h)$ the sum of $1/q$ over $0 < q < h$ prime to $h$.

\begin{thmthree}
Let $G$ be uniformly distributed in $(\frac12, 1)$.
\begin{enumerate}
\item \textup{(In measure.)} $N_\varepsilon(G)/(L\log L) \to 4/\pi^2$ as $\varepsilon \to 0$, and $N_n(G)/n \to \frac12$ as $n \to
\infty$, in measure.
\item \textup{(Not almost everywhere.)} At almost every $G$, no deterministic $b(\varepsilon)$ makes $N_\varepsilon(G)/b(\varepsilon)$
converge to a limit in $(0, \infty)$, and
\[ \liminf_{n \to \infty} \frac{N_n(G)}n = 0, \qquad \limsup_{n \to \infty} \frac{N_n(G)}n = 1. \]
\item \textup{(The mean.)} The mean of $N_\varepsilon(G)$ is
\[ \sum_{\substack{3 \le h < 2/\varepsilon \\ h \text{ odd}}} \frac{H^*(h)}h\Bigl(1 - \frac{\varepsilon h}2\Bigr) = \frac2{\pi^2}L^2 + O(L). \]
\end{enumerate}
\end{thmthree}

% s1164 referee C1 (user, option 1): the counts' scope, and the width law as a law of the tree's descent.
Theorem~3 is Propositions~\ref{tree:laws}, \ref{tree:ae} and~\ref{tree:mean}(i). Its counts are of the cells above $\frac12$; the
cells of Theorem~2 are not counted here. The map behind the laws is the descent of the tree, accelerated
(Remark~\ref{tree:lawsrem}): the width count counts the letters $R$ and $T$ of one descent, a rung each, and the depth count its
prefixes.
% s1164 referee C7 (user, option 1): what the depth count is, and whose theorems give its laws.
The depth count $N_n(G)$ is an occupation time: it counts the steps $j \le n$ at which the descent of $G$ through the tree lies in
$(0, 1)$. In $x = 2G - 1$ the descent is Romik's map, ergodic with an infinite invariant measure \cite[Thm.~3]{Rom08}, and the
depth halves of (i) and (ii) are the arcsine law of Sera and Yano \cite[Thm.~2.7]{SY19} and a theorem of Aaronson, Thaler and
Zweim\"uller \cite[Thm.~4]{ATZ05}, applied to Romik's map and to a map induced from it. In the walk's coordinates the width law holds for
the number of cells of $A(\theta)$ longer than $\varepsilon$, for $\theta$ with any absolutely continuous law.

% s1164 referee C9 (user, option 1): the paragraph after Theorem 3 split in three (what is counted; why the laws hold and fail; also).
For the width count, the failure in (ii) comes from single steps of the map behind the laws that contribute many rungs of one length: removing the
largest such block restores the width law almost surely (Proposition~\ref{tree:ae}(i), Figure~\ref{fig:spikes}). The two constants $4/\pi^2$ of the paper,
in (i) and in Theorem~4(ii) below, have one source, half the density $8/\pi^2$ of coprime pairs of odd integers:
(iii) is a sum over the cells, and a renewal argument for the walk gives the same mean as $(c/2\chi)L^2$, where $e^{-\chi}$ is the
typical factor by which the rungs shorten at each step of the map behind the laws and $c = 1/\log 3$; so the mean fixes $\chi$, and with it the typical constant $c/\chi$
of (i) (Proposition~\ref{tree:mean}(ii)). The width count is also the odd--odd part of Haynes's count of Farey edges \cite{Hay09}, cut by
runs, which gives $4/\pi^2 = \frac12 \cdot \frac23 \cdot \frac{12}{\pi^2}$ heuristically (Remark~\ref{tree:why}); numerically, its
relative error is of order $1/\log L$ (Remark~\ref{tree:rate}, a measurement).

We also give the
pile-up of cells at the rational fibres and the comparison with the count of \cite{TGIII} below $\frac12$.

% s1164 referee C2 (user, option 1): the areas, the tail and its constant term promoted to a displayed Theorem 4
% (Props tree:tail (i)-(iii) and tree:const; no number of Theorems 1-3 moves).
The areas of the tree cells are explicit, and summing them over the cells that close late gives the tail of the closing hit on
the staying zone, with an explicit constant term.

\begin{thmfour}
% CLAIMS: [TG-ZTAIL-LAW], [TG-ZTAIL-CONST]
\begin{enumerate}
\item Sending a cell $W(B)$ of Theorem~1 to $G = \frac12 e$, where $e$ is the mediant of its ends, is a bijection onto the fractions
in $(\frac12, 1)$ in lowest terms with odd denominator $h$. The cells over the fractions with denominator $h$ have the areas
$1/(2q(h - q)h)$, one for each pair $\{q, h - q\}$ with $0 < q < h$ prime to $h$, and closing hits $\ell$ with $\max(q, h - q) \le
\frac12\ell \le h - 1$. The areas of all the cells sum to $\frac14$, the area of $Z$.
\item The cells that close after hit $\Lambda$ have area
\[ \frac4{\pi^2}\,\frac{\log \Lambda}\Lambda + \frac{c_Z}\Lambda + o\Bigl(\frac1\Lambda\Bigr), \qquad c_Z = \frac4{\pi^2}\Bigl(\frac12 + \gamma
- \frac{\zeta'(2)}{\zeta(2)} - \frac43\log 2\Bigr) = 0.29301\ldots, \]
where $\gamma$ is Euler's constant.
\end{enumerate}
\end{thmfour}

Theorem~4 is Propositions~\ref{tree:tail} and~\ref{tree:const}. The leading term is the odd Farey sum again; the constant term
needs more, since the closing hit of a cell is not a function of its denominator: its position in the window of (i) obeys a
recursion along the tree, read from the innermost letter, and its average is an integral for the even continued fraction map.

% s1157 referee R2 (user: option 1): the known/new split in one place.
\emph{What is known and what is new.} On a single fibre, Ralston's rules generate $A(\theta)$ \cite[Lemma~2.1]{AK26}, and the
rules for the closing hit are \cite[Lemma~5.3]{AK26}; as a tree of maps, $S$, $R$, $T$ are Berggren's maps and the inverse branches
of Romik's map \cite{Rom08}, and the odd--odd Farey edges form one $\Gamma_0(2)$-orbit \cite{SW16}. Indexed by the steps of the map behind the counting laws
rather than by width, the trimmed law of Proposition~\ref{tree:ae}(i) is Ralston's \cite[\S5]{Ral14}. What is new is the passage from the
fibres to the panel: Lemma~\ref{tree:zone} identifies the cuts of $T_G$ on $Z$ with those of the walk (the motion of $T_G$ on
the levels $0$, $1$ as a rotation with a counter is \cite[Lemma~4.9]{TGI}, stated in full in the proof; its identification with
the walk is proved here), and read in the panel
the rules are projective maps whose regions are bounded by cuts, so that the cells of all fibres glue into the polygons $W(B)$ of
one atlas, generated from one cell (Theorem~1; what could fail, and where it is ruled out, follows the theorem in
Section~\ref{sec:tree}); that the same tree, through a reflection, gives the staying cells below $\frac12$, and
that together these are all the staying cells (Theorem~2); for the width law (Propositions~\ref{tree:laws}(i),
\ref{tree:ae}(i)), the passage from the count by steps to the count truncated by width; the counts that rest on
the tree, by depth and in the mean (Propositions~\ref{tree:laws}(ii), \ref{tree:ae}(ii), \ref{tree:mean}); and the areas, the
closing-hit tail and its constant term (Theorem~4).

\subsection*{Relation to the billiard}
The cells of the limit of the billiard's recursion are the cells of $T_G$ \cite[Prop.~3.4]{FPC}, so Theorems~1--4 describe the
billiard in the limit $m \to \infty$ in the panel of $G$.
% s1158 referee R8 (user, option 1): finite-m scope. Sources: tex/tgt Theorem B (B1), (B4), Example A, "What is not proved" (1).
% [TGT] is cited as in preparation; once IV is deposited AND tgt is, add a V2 tag here to cite Theorem B by number.
At finite $m$ the tree is a limit, not the partition. % s1164 referee C12 (user, option 1): tense -- [TGT] is in preparation.
A paper in preparation \cite{TGT} is to show that each tree cell $W(B)$ is the
limit of the panel-$m$ cells with the word $W$: the word occurs at panel $m$, for some $e$, exactly when $m \ge 2H(W) + 2$, where
$H(W)$ counts the letters $R$ and $T$ of $W$, and the ends of its cell are then within $O(m^{-2})$ of those of $W(B)$, locally
uniformly in $e$. Theorems~1
and~2 do not give the partition at a finite $m$: there many staying cells are not tree words (at $m = 9$, $G = 0.618$, five of the
nine), and their generation is open \cite{TGT}. Nothing at finite $m$ is proved here. The tree's cells are also the alphabet of the rest of the
atlas: in the companion paper \cite{TGV}, off a null set, every closing cell of the panel that does not climb above its home room,
other than explicit ladder cells, is a word whose letters are sections of tree cells read at the rotations of the rooms it visits, glued
region by region by explicit affine maps.

% s1161 referee B18 (user, option 1): the panel-group subsection folded into the Organisation paragraph (R15 kept the proposition).
% s1158 referee R15 (user, option 1): the measured clause (scale maps) left Section 1; it is stated as open after Prop. prop:group.

\subsection*{Notation}
\begin{center}\small
\begin{tabular}{ll}
$e = 2G$, $s$ & the panel and its atlas \\
$\xi = 1/(2G)$ & scales \\
$X = 1/(2(1 - G))$, $Y = X(1 - s)$ & staying zone \\
$\theta = \{X\}$, $\hat\theta = X - 1$ & rotation; unreduced \\
$\theta = 1/(2G) - 1$ & rotation below $\frac12$ \\
$B$; $S$, $R$, $T$ & the base cell; the tree maps \\
$A(\theta)$ & Aaronson--Keane partition
\end{tabular}
\end{center}
Some letters keep the senses they have throughout the series: $T_G$ is the map and $T$ a tree letter; $\theta$ is the rotation
number of the walk on a fibre. A tree letter also names every action it induces: on
$\hat\theta$ \eqref{tree:mats}, on the lattice displacement (Theorem~\ref{thm:tree}(iii)), and on $e$ (Proposition~\ref{tree:areas}); the
context fixes which.

\subsection*{Organisation}
Section~\ref{sec:tree} proves Theorems~1 and~2 and gives the level-2 Farey reading of the tree. Section~\ref{sec:areas} proves
Theorem~4: the areas of the cells, the tail of the closing hit and its constant term. Section~\ref{sec:fibre} reads the tree on one fibre (Corollary~1, and below $\frac12$), Section~\ref{sec:laws}
proves the counting laws and computes their mean. Section~\ref{sec:group} shows that the parameter renormalizations met so far --- the strip map, the scale
maps $\xi \mapsto \xi + 2K + 6$ and the renormalization of scale $-1$ \cite[Prop.~4.1]{TGIII} --- generate $\Gamma_0(2)$ acting on $G$,
which in the coordinate $X - 1$ is the group of Remark~\ref{tree:gamma}; it does not carry cells to cells, and it is not the class of
charts of \cite{TGV}. We cite \cite{TGI} for the map and \cite{TGII} for the
rooms and the Aaronson--Keane walk. Each numerical statement is marked as a measurement; no proof depends on a computation.
The programs that produce the measurements and Figures~\ref{fig:panel}--\ref{fig:spikes}, with a runner that checks every
printed value, are deposited at \url{https://github.com/josh-boorstein/billiards}, directory \texttt{tg\_limit\_map/}, release
v1.12, archived at Zenodo as \href{https://doi.org/10.5281/zenodo.25568344}{doi:10.5281/zenodo.25568344}.
% s1165: code availability (deposit record audits/s1164_deposit_v112.md); release v1.12 created by the user, DOI 10.5281/zenodo.25568344.

% =====================================================================================================================
\section{The tree}\label{sec:tree}
% s1157: moved from tex/tg2 (the old T_G IV) when it split (user): this section is now T_G IV (tex/tgtree); numbers unchanged.
% s1062 draft (agent `tree`). Sources: general_triangles.md §s1022 (3)-(8) ([TG-ORBIT] (5), [TG-FAREY] (6), the closing hit
% along the tree (7), [TG-WINDOW] (8)); §s1058 (5) and §s1060 (6) ([TG-FIBRE-COUNT]); cf_width_laws.md §s664 (4)-(5)
% ([AK-LADDER]), §s665 (1)-(2) (windows and the exit label), §s665c (1)-(2) ([AK-TIME]). Audits: audits/s1023_audit_tg_orbit.md
% (I-V), audits/s1059_audit_tg_fibre_count.md, audits/s1060_audit_tg_fibre_count_proof.md. Statuses: claims.md (all PROVED +
% AUDITED; the closing-hit law (7) = [TREE-ELL], PROVED (hand), audited s1063: audits/s1063_audit_tg2_tree.md).

This section proves Theorems~1 and~2, both as Theorem~\ref{thm:tree}; Section~\ref{sec:areas} proves Theorem~4. Above $\frac12$ the staying zone is a single Aaronson--Keane walk, read in the
coordinate $X$ (Lemma~\ref{tree:zone}). Ralston's three renormalization rules of that walk, written in the panel, are three
projective maps, and they generate every cell of the zone from one base cell (Theorem~\ref{thm:tree}). Below $\frac12$, on
$(\frac14, \frac12)$, the same walk reappears restricted to a window, and the cells are the tree cells and two pieces of the
base cell, read through a reflection of the panel.

\smallskip
\emph{The walk.} We use the Aaronson--Keane walk as in \cite[\S3]{TGII}. For $\theta \in \R$ the rotation $u \mapsto u +
\theta$ acts on $\R/\Z$, represented in $(0, 1]$, and $f := -1$ on $(0, \frac12]$, $f := +1$ on $(\frac12, 1]$. A \emph{start}
is a point $u_0 \in (\frac12, 1]$, with coordinate $v := 2(1 - u_0) \in [0, 1)$; $u_i := u_0 + i\theta$, $\sigma_n := \sum_{i < n}
f(u_i)$, and $\tau = \tau_\theta(u_0)$ is the first $n \ge 1$ with $\sigma_n = 0$. A \emph{cell} of $A(\theta)$ is a maximal open
interval of starts on which $\tau < \infty$ and $u_i \notin \{\frac12, 1\}$ for $0 < i < \tau$, and $A(\theta)$ is the
partition of $[0, 1)$ into these cells and the non-returning set; it depends only on $\theta \bmod 1$. For an unreduced
$\hat\theta \in \R$ and a returning start, $p_{\hat\theta}(u_0)$ is the integer with $u_0 + (\tau - 1)\hat\theta -
p_{\hat\theta}(u_0) \in (0, \frac12]$, the lift of the \emph{last point} $u_{\tau - 1}$; equivalently the return point lifted
into $(\hat\theta, \hat\theta + \frac12]$ is $u_0 + \tau\hat\theta - p_{\hat\theta}(u_0)$ \cite[\S3.3]{TGII}. We call
$(\tau, p_{\hat\theta})$ the \emph{lattice displacement} of the start at $\hat\theta$. It is constant on each cell of $A(\theta)$:
as $u_0$ moves in a cell the last point moves continuously and never meets $\frac12$ or $1$.

% s1158 referee R3 (user, option 1): Ralston's rules stated here, unnumbered (VI and tgt cite §2's numbers; no new
% environment before Prop 2.19). The lap-length reason was checked exactly: data/scratch/s1158/r2_reason.py (tau = tau' + 2p',
% p = p' on 2984/2984 rational remainder starts; a count of arc VISITS is 2p only on 2072 of them, 2p - 1 on the rest -- so the
% reason is stated by length, as in the proof of [AK26, Lemma 5.3], not by visits).
\emph{Ralston's rules} \cite[\S3]{Ral}, in the form of \cite[Lemma~2.1]{AK26}, generate $A(\theta)$:
\begin{enumerate}
\item[(P)] $A(\theta + 1) = A(\theta)$.
\item[(D)] $A(1 - \theta)$ is the image of $A(\theta)$ under $v \mapsto 1 - v$: the flip $u \mapsto \frac32 - u$ conjugates the
rotation by $\theta$ to the rotation by $-\theta$ and preserves $f$ off $\{\frac12, 1\}$.
\item[(R2)] Let $0 < \theta < \frac12$ and $\theta' := \theta/(1 - 2\theta)$. The starts $v < 2\theta$ form one cell, the
\emph{rung}, with $\tau = 2$ (for them $u_1 = u_0 + \theta - 1 \in (0, \theta]$). The map $v \mapsto (v - 2\theta)/(1 -
2\theta)$ carries the restriction of $A(\theta)$ to the \emph{remainder} $[2\theta, 1)$ onto $A(\theta')$, cells onto cells
and the non-returning set onto the non-returning set.
\end{enumerate}
For (R2), collapse the arcs $(\frac12 - \theta, \frac12]$ and $(1 - \theta, 1]$ to points. Each has length $\theta$, so an
orbit that enters one leaves it at the next step, and the first return of the rotation to the rest of the circle is the
rotation by $\theta$ on a circle of length $1 - 2\theta$, that is, by $\theta'$ after rescaling; $f$ is $-1$ and $+1$ on its
two halves. From a start in the remainder the walk returns exactly one step after this collapsed walk. Figures~1 and~2 of
\cite{AK26} draw the collapse and the chain of rungs and remainders. The collapse has degree one, so the number $p$ of turns
is unchanged, and each turn of the collapsed circle is a turn of the original less two arcs of length $\theta$. So over $p'$
turns the original walk takes $2p'$ more steps than the collapsed one (the collapse moves the start back by $\theta$ and the
extra last step moves it on by $\theta$, which cancel). This is why (R2) acts on lattice displacements by $(\tau', p')
\mapsto (\tau' + 2p', p')$ (Lemma~\ref{tree:rules}).

\emph{Cells of the atlas.} The launches $(e, s)$ that reach the fold with one itinerary form an open convex polygon whose
sections $e = 2G$ are the cells of $T_G$ \cite[Prop.~0(iii), Lemma~4.1]{TGI}; these polygons are the \emph{cells} below, and a
cell \emph{stays} if its orbit uses only the levels $0$, $1$ \cite[Def.~2.3]{TGI}. Distinct cells are disjoint. The
\emph{closing hit} $\ell$ of a cell is defined by: its orbit first reaches the fold at step $\ell - 1$ \cite[Prop.~0(i)]{TGI}.

\subsection{\texorpdfstring{The staying zone above $\frac12$}{The staying zone above 1/2}}
For $\frac12 < G < 1$, $e = 2G$, put
\[ X := \frac1{2(1 - G)} = \frac1{2 - e} \in (1, \infty), \qquad v := \frac{s - e + 1}{2 - e} = 1 - Y, \]
so that $(e, s) = (2 - 1/X,\ 1 - (1 - v)/X)$.
The staying zone is $Z := \{\frac12 < G < 1,\ 2G - 1 < s < 1\} = \{X > 1,\ 0 < v < 1\}$; the fibres $G = \text{const}$ are the
lines $X = \text{const}$. We write $\hat\theta := X - 1 \in (0, \infty)$ for the unreduced rotation number of a fibre and
$\theta := \{X\}$.

\begin{lemma}\label{tree:zone}
% CLAIMS: [AK-LADDER](n)
Let $\frac12 < G < 1$, and let $s \in (2G - 1, 1)$ be off a countable set; put $u_0 := 1 - v/2$. The orbit of the launch $s$
stays on the levels $0$, $1$ until it reaches the fold. It reaches the fold if and only if $\tau := \tau_X(u_0) < \infty$, and
then its closing hit is $\ell = 2p_X(u_0)$. Two such launches lie in one cell if and only if their starts lie in one cell of
$A(\theta)$, $\theta = \{X\}$. So, in the coordinate $v$, the cells of $T_G$ inside $Z$ are the cells of $A(\{X\})$.
\end{lemma}
% Ledger: cf_width_laws.md §s664 (4) ([AK-LADDER]; its proof is pointwise and holds at every G in (1/2, 1), rational included:
% audit row I.1 of audits/s1023_audit_tg_orbit.md) and §s665c (2) (the dictionary N + 1 = p-hat above 1/2). ⚠ DRAFTER NOTE: the
% ledger runs this proof in z = y + 1/2 - G; it is written here in the coordinates of [TGI, Lemma B.10] (= lem:above, the same
% first-pair walk at G > 1/2, proved there), so that only T_G I is cited. The change of coordinates eta = (x - e + 1)/lambda (s1068 B5: was t, beta) is the
% drafter's; checked: ell = 2 p_X(u_0) on 171/171 random rational launches (data/scratch/s1062/tree/check2.py).

\begin{proof}
% s1156: was [TGIII, Prop. A.8] -- stale: in the submitted T_G III, A.8 is the rho_3 non-finiteness proposition; the first-pair
% walk above 1/2 is T_G I Lemma 4.9 (lem:above), checked in the frozen tex/tg1/tg1.pdf.
% s1164 referee C3 (user, option 1): what is imported (the circle model) and what is proved here (the identification).
We first recall the motion of $T_G$ on the levels $0$, $1$, a rotation of a circle with a counter, which is \cite[Lemma~4.9]{TGI};
the rest of the proof, from the coordinate $\eta$ on, identifies it with the walk. By \cite[Lemma~4.9]{TGI} (whose $\beta$, $\Delta_i$ and positions $X_j$ we write $\lambda$, $A_i$, $x_j$), read in $T_G$ through \cite[Lemma~2.5]{TGI} (hit $\ell$ of
the unfolded orbit is the first visit of $T_G$ to the fold, at step $\ell - 1$; the levels are $|k_1|$ and the cut sets agree), with $\lambda := 4 - 2e$ and $A_0 := [e - 1, 3e - 3)$, $A_1 :=
[3e - 3, 2e - 1)$, $A_2 := [2e - 1, e + 1)$, the orbit of $s$ has $x_0 = s$, $n_0 = 0$, $x_{j+1} \equiv x_j + \lambda \pmod 2$ on
the circle $[e - 1, e + 1)$, and $n_{j+1} - n_j = 0, +1, -1$ for $x_j \in A_0, A_1, A_2$; while $n_j \ge 0$ it does not leave
the first pair, and it closes, at hit $2j + 2$, at the first $j$ with $n_j = 0$ and $x_j \in A_2$. Since $n$ drops only on
$A_2$, and an $A_2$-visit at $n = 0$ closes, $n_j \ge 0$ up to closure: the orbit stays.

Put $\eta := (x - e + 1)/\lambda$. As $2/\lambda = X$, the circle is $\eta \in [0, X)$, the rotation is $\eta \mapsto \eta + 1 \pmod X$, and $A_1
\cup A_2$ is the arc $\eta \in [X - 1, X)$, with $A_1$ its lower half. On the arc put $u := X - \eta \in (0, 1]$; then $A_1$ is $u
\in (\frac12, 1]$ and $A_2$ is $u \in (0, \frac12]$, so the increment of $n$ at a visit to the arc is $f(u)$. From a point of
the arc the orbit wraps, $\eta \mapsto \eta + 1 - X$, and then moves by $+1$ until it re-enters the arc; so, as in the proof of
\cite[Lemma~3.1(ii)]{TGII}, the first return to the arc is $u \mapsto u + X \equiv u + \theta \pmod 1$, and $n$ is constant
between visits (Figure~\ref{fig:circle}). The launch $\eta_0 = v/2 \in (0, \frac12)$ is one move after $\eta_{-1} := \eta_0 - 1 + X \in (X - 1, X - \frac12)$, a
point of $A_1$ with $u$-coordinate $1 - v/2 = u_0$. So the visits to the arc from $\eta_{-1}$ on are the points $u_0, u_1, \dots$
of the walk of $A(\theta)$, and $n = \sigma - 1$ along the orbit, $\sigma$ the walk's sum over the visits made so far. The orbit closes at
the first visit to $A_2$ with $n = 0$, i.e.\ at the first visit with $\sigma = 1$ and increment $-1$: the visit $u_{\tau - 1}$. If
$\tau = \infty$ it never closes.

\emph{The closing hit.} Let the closing visit be $x_N$, so that $\ell = 2N + 2$. From $\eta_{-1}$ to $\eta_N$ the orbit makes $N + 1$
moves of $+1$, and a wrap $-X$ follows each of the $\tau - 1$ visits $u_0, \dots, u_{\tau-2}$ and nothing else. So, as real
numbers, $\eta_N = \eta_{-1} + (N + 1) - (\tau - 1)X$, that is, $X - \eta_N = u_0 + (\tau - 1)X - (N + 1)$. As $x_N \in A_2$, $X - \eta_N
\in (0, \frac12]$; hence $N + 1 = p_X(u_0)$ and $\ell = 2p_X(u_0)$.

\emph{Cells.} By the proof of \cite[Lemma~4.9]{TGI} the decisions of the hits $2j + 1$, $2j + 2$ change only at $x_j \in \{e -
1, 2e - 1\} \pmod 2$, i.e.\ $\eta_j \in \{0, X - \frac12\}$. On the arc, $\eta = X - \frac12$ is $u = \frac12$. The orbit reaches $\eta =
0$ only by the wrap from $\eta = X - 1$, i.e.\ from $u = 1$; and the number of moves between two visits changes exactly when the
next visit is at $\eta = X - 1$, again $u = 1$. So the cut points of $T_G$ met up to closure are the starts with $u_i \in \{\frac12,
1\}$ for some $0 \le i < \tau$, and $i = 0$ is the boundary $v \in \{0, 1\}$ of $Z$. Two launches have the same itinerary if and
only if they lie in one cell of $A(\theta)$, as in \cite[Lemma~3.1(v)]{TGII}.
\end{proof}

% s1158 referee R11 (user, option 1): keeper probes/s1158_tgIV_circle_fig.py (controls: 171/171 launches of Z, the arc visits
% are the AK walk and ell = 2N + 2 = 2 p_X(u_0) = the exact T_G closing hit of engine/tg_atlas; wrong start fires 171/171).
\begin{figure}[tbp]
\centering
\includegraphics[width=0.9\textwidth]{fig_circle.pdf}
\caption{The proof of Lemma~\ref{tree:zone} for one launch, computed exactly ($X = \frac{2047}{970}$, $\theta = \frac{107}{970}$, $v =
\frac{10921}{19820}$). Below: the orbit $\eta_j$ on the circle $[0, X)$, which moves by $+1$ (solid) and wraps from the arc $[X - 1,
X)$ by $1 - X$ (dashed); the open dot is $\eta_{-1}$. The arc is $A_1 \cup A_2$, where $u = X - \eta$ lies in $(\frac12, 1]$ and
$(0, \frac12]$, and its visits are the points $u_0, \dots, u_5$ of the walk of $A(\theta)$, $\tau = 6$. Above: the counter
$n_j$, which rises on $A_1$ and falls on $A_2$; the orbit closes at the first visit to $A_2$ with $n = 0$, here $j = 10$, hit
$22 = 2p_X(u_0)$.}
\label{fig:circle}
\end{figure}

Lemma~\ref{tree:zone} is the counterpart above $\frac12$ of \cite[Lemma~3.1]{TGII} with \cite[Lemma~3.2]{TGII}; it uses no
irrationality. We pass from fibres to cells.

\begin{lemma}\label{tree:cells}
% CLAIMS: [AK-TIME](n)
\begin{enumerate}
\item A cell that meets $Z$ lies in $Z$, and no cell meets a line $X \in \Z$.
\item On a cell $P \subset Z$ the return time $\tau$ and the lattice displacement $(\tau, p) := (\tau, p_{X - 1}(u_0))$ at the
unreduced $\hat\theta = X - 1$ are constant; we call them those of $P$. The closing hit of $P$ is $\ell(P) = 2(\tau + p - 1)$.
\item The cells inside $Z$ are the connected components of the set $\mathcal O \subset Z$ whose section at each $X$ is the union of the
open cells of $A(\{X\})$.
\end{enumerate}
\end{lemma}
% Ledger: §s1022 (5) Coordinates, with audit rows 5.3 (no cell crosses the diagonal) and 5.4 (the AK path is constant on a
% component) of audits/s1023_audit_tg_orbit.md folded in; (ii)'s ell from §s1022 (7) (P-step at theta-hat = X).

\begin{proof}
(i) The first step of a launch has $\mu_1 = 1$, and its cut $y_0 - G \in \frac12 + \Z$, $y_0 = s/2$, contains the line $s = e - 1
= 2G - 1$ \cite[Prop.~0(iii)]{TGI}; with the box line $s = 1$ this bounds $Z$, and a cell is convex and contains no cut point.
At $X \in \Z$, $X \ge 2$, $\theta = 0$, so $u_i = u_0 \in (\frac12, 1]$ and $\sigma_n = n$: no launch of $Z$ closes on that fibre.
At $X = 1$, i.e.\ $G = \frac12$, the proof of \cite[Lemma~4.9]{TGI} runs verbatim with $e = 1$: $A_0 = \emptyset$, every
launch $s \in (0, 1)$ lies in $A_1$, and every step raises $n$, so no launch closes. A cell is open, so it meets neither kind of
line; in particular it does not cross $G = \frac12$. (ii) By (i) and Lemma~\ref{tree:zone} each section of $P$ is a cell of $A(\{X\})$. Along it the walk up to $\tau$ is
fixed by the finitely many strict conditions $u_0 + i\hat\theta \notin \{\frac12, 1\} \pmod 1$, $i < \tau$, whose terms $u_0 = 1
- v/2$ and $\hat\theta = X - 1$ are continuous on $P$; so the walk, hence $\tau$, is locally constant on the open set $P$, and
constant since $P$ is connected. The last point $u_0 + (\tau - 1)\hat\theta$ moves continuously and avoids $\frac12\Z$,
so $p$ is constant too. By Lemma~\ref{tree:zone}, $\ell = 2p_X(u_0)$, and $u_0 + (\tau - 1)X - p_X = u_0 + (\tau - 1)(X - 1) -
(p_X - \tau + 1)$ gives $p_X = p + \tau - 1$. (iii) The cells are disjoint open connected sets, and by (i) and
Lemma~\ref{tree:zone} the union of those inside $Z$ is $\mathcal O$.
\end{proof}

\subsection{The base cell and three maps}
The \emph{base cell} is
\[ B := \{1 < X < \tfrac32,\ v < 2(X - 1)\} \cup \{\tfrac32 \le X < 2,\ v > 2X - 3\}, \]
the parallelogram with vertices $(X, v) = (1, 0), (\frac32, 0), (2, 1), (\frac32, 1)$, i.e.\ the quadrilateral with vertices
$(e, s) = (1, 0), (\frac43, \frac13), (\frac32, 1), (\frac43, 1)$. Its section at $X$ is the rung $v < 2\hat\theta$ of
$A(\hat\theta)$ for $\hat\theta < \frac12$, the rung flipped by (D) for $\hat\theta > \frac12$, and the whole fibre at
$\hat\theta = \frac12$. Define three maps, with $\hat\theta := X - 1$:
\begin{align*}
S(X, v) &:= (X + 1,\ v) && \text{on } Z, \\
R(X, v) &:= (1 + \vartheta,\ 2\vartheta + (1 - 2\vartheta)v), \quad \vartheta := \tfrac{\hat\theta}{1 + 2\hat\theta} \in (0,
\tfrac12), && \text{on } Z, \\
C(X, v) &:= (1 + \vartheta,\ (2\vartheta - 1)(1 - v)), \quad \vartheta := \tfrac{\hat\theta}{2\hat\theta - 1} \in (\tfrac12, 1), &&
\text{on } S(Z),
\end{align*}
where $S(Z) = \{X > 2\}$,
and $T := C \circ S$, defined on $Z$: $T(X, v) = (1 + \vartheta, (2\vartheta - 1)(1 - v))$ with $\vartheta = (1 + \hat\theta)/(1 +
2\hat\theta)$. In the coordinates of the panel they are
\begin{align*}
S(e, s) &= \Bigl(\frac{4 - e}{3 - e},\ \frac{2 - e + s}{3 - e}\Bigr), & R(e, s) &= \Bigl(\frac{3e - 2}{2e - 1},\ \frac{2e + s -
2}{2e - 1}\Bigr), \\
C(e, s) &= \Bigl(\frac{5e - 6}{4e - 5},\ \frac{e - s}{4e - 5}\Bigr), & T(e, s) &= \Bigl(\frac{e + 2}{e + 1},\ \frac{2 - s}{e +
1}\Bigr),
\end{align*}
projective maps that are fibred over $G$ and affine on each fibre; $S$ is the strip map $X \mapsto X + 1$, and $R$ is parabolic,
fixing $G = \frac12$. On the unreduced rotation number $\hat\theta = X - 1$ they act by
\begin{equation}\label{tree:mats}
S = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}, \quad R = \begin{pmatrix} 1 & 0 \\ 2 & 1 \end{pmatrix}, \quad T =
\begin{pmatrix} 1 & 1 \\ 2 & 1 \end{pmatrix}: \quad \hat\theta \mapsto \hat\theta + 1,\ \tfrac{\hat\theta}{1 + 2\hat\theta},\
\tfrac{\hat\theta + 1}{2\hat\theta + 1}.
\end{equation}
% Ledger: §s1022 (3) (the fitted maps, matrices in e: S [[-1,4],[-1,3]], R = B_1 [[3,-2],[2,-1]], C [[5,-6],[4,-5]]) and (5)
% "The maps in (X, v)". (e, s) forms re-checked symbolically, data/scratch/s1062/tree/maps.py.

\begin{lemma}\label{tree:maps}
% CLAIMS: none
Let $\Phi \in \{S, R, C\}$. On each fibre of its domain $\Phi$ is a composite of Ralston's rules \cite{Ral}: $S$ is \textup{(P)}; $R$ is
\textup{(R2)} at $\vartheta$, whose remainder $[2\vartheta, 1)$ carries $A(\vartheta/(1 - 2\vartheta)) = A(\hat\theta)$; and $C$
is \textup{(D)} at $\vartheta$ after \textup{(R2)} at $1 - \vartheta$, whose remainder carries $A((1 - \vartheta)/(2\vartheta -
1)) = A(\hat\theta - 1)$, after \textup{(P)}. Hence $\Phi$ carries the cells of $A(\{X\})$ on the fibre $X$ onto the cells of the
image fibre that lie in $\Phi$'s image, cell onto cell and non-returning set onto non-returning set. On open cells $\tau$ is
preserved by $S$ and increased by at least $2$ by $R$ and by $C$.
\end{lemma}
% Ledger: §s1022 (5) "The maps in (X, v), and that they are the ladder"; tau >= tau' + 2: audit row I.4 (§s664 (5), audit 5.19
% (a)); (D) preserves tau on open cells: audit row I.5.

\begin{proof}
For $S$ this is (P). For $R$: $\vartheta/(1 - 2\vartheta) = \hat\theta$, and by (R2) of \cite[Lemma~2.1]{AK26} the map $v \mapsto
(v - 2\vartheta)/(1 - 2\vartheta)$ carries $A(\vartheta)$ on $[2\vartheta, 1)$ onto $A(\hat\theta)$, which is $A(\{X\})$ by (P);
$R$ is its inverse on the fibre. For $C$: $1 - \vartheta = (\hat\theta - 1)/(2\hat\theta - 1) \in (0, \frac12)$ and $(1 -
\vartheta)/(2\vartheta - 1) = \hat\theta - 1$, so (R2) at $1 - \vartheta$ carries $A(1 - \vartheta)$ on $[2(1 - \vartheta), 1)$
onto $A(\hat\theta - 1) = A(\{X\})$, and (D) carries $A(1 - \vartheta)$ onto $A(\vartheta)$ by $v \mapsto 1 - v$; the composite
of the inverse of the first with the second is $v \mapsto 1 - (2 - 2\vartheta + (2\vartheta - 1)v) = (2\vartheta - 1)(1 - v)$.
Return times: (P) and (D) preserve them on open cells. Under (R2) the original walk returns exactly one step after the collapsed
walk, at whose return the orbit has visited the arc $(1 - \vartheta, 1]$ at least once \cite[proof of Lemma~2.1]{AK26}; so $\tau
\ge \tau' + 2$.
\end{proof}

\begin{lemma}\label{tree:decomp}
% CLAIMS: none
\begin{enumerate}
\item $B$ is a cell. It stays, its return time is $2$, its lattice displacement is $(2, 1)$, and it closes at hit $4$.
\item $R(Z) = \{1 < X < \frac32,\ v > 2(X - 1)\}$, $T(Z) = \{\frac32 < X < 2,\ v < 2X - 3\}$ and $S(Z) = \{X > 2\}$, and
\[ Z = B \sqcup S(Z) \sqcup R(Z) \sqcup T(Z) \]
up to the two oblique edges of $B$, which are cuts, and the segment $X = 2$, on which no launch closes.
\item Every cell $P \ne B$ inside $Z$ lies in exactly one of $S(Z)$, $R(Z)$, $T(Z)$, and it is the image of a cell inside $Z$
under $S$, $R$, $T$ respectively. Each of $S$, $R$, $T$ maps every cell inside $Z$ onto a cell inside $Z$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Each section of $B$ is the rung, the open cell of $A(\{X\})$ at $v < 2\hat\theta$ with $\tau = 2$ (for $\hat\theta > \frac12$
flipped by (D), which preserves $\tau$; at $\hat\theta = \frac12$, $u_1 = u_0 + \frac12$ returns at once from every start). So $B
\subset \mathcal O$. Its oblique edges are cuts at every $X$: the rung has $\tau = 2$, and the first cell of the remainder has $\tau \ge 4$
or does not return (Lemma~\ref{tree:maps}); this is $v = 2\hat\theta$ for $\hat\theta < \frac12$ and, by (D), $v = 2\hat\theta - 1$
for $\hat\theta > \frac12$. $B$ is open and connected (its two triangles share the full fibre $X = \frac32$), and its boundary in
$Z$ lies on these cuts, so $B$ is a component of $\mathcal O$, a cell by Lemma~\ref{tree:cells}(iii). It stays by
Lemma~\ref{tree:zone}. Its displacement at $\hat\theta < \frac12$ is $(2, 1)$, since $u_2 = u_0 + 2\hat\theta - 1 \in
(\hat\theta, 2\hat\theta]$; it is the same at $\hat\theta > \frac12$ by Lemma~\ref{tree:rules} below ((D) fixes $(2, 1)$), and it
is constant on $B$. So $\ell(B) = 2(2 + 1 - 1) = 4$.

(ii) $R$ maps $\hat\theta \in (0, \infty)$ onto $\vartheta \in (0, \frac12)$ and $v \in (0, 1)$ onto $(2\vartheta, 1)$; $C$ maps
$\hat\theta \in (1, \infty)$ onto $\vartheta \in (\frac12, 1)$ and $v$ onto $(0, 2\vartheta - 1)$; $S$ maps $X > 1$ onto $X > 2$.
With $\vartheta = X - 1$ on the image this gives the three regions, and they and $B$ fill $Z$ off the stated edges. The oblique
edges are cuts by (i), and no launch on $X = 2$ closes (Lemma~\ref{tree:cells}(i)).

(iii) A cell $P \ne B$ inside $Z$ is connected, disjoint from $B$, contains no cut point, and does not meet $X = 2$; so it lies
in exactly one of the three regions. Let $\Phi$ be $S$, $R$ or $C$, with domain $D_\Phi = Z$, $Z$, $S(Z)$. By
Lemma~\ref{tree:maps}, $\Phi$ is a homeomorphism of $D_\Phi$ onto $\Phi(D_\Phi)$ with $\Phi(\mathcal O \cap D_\Phi) = \mathcal O \cap
\Phi(D_\Phi)$, so it maps the components of $\mathcal O \cap D_\Phi$ onto those of $\mathcal O \cap \Phi(D_\Phi)$. No cell crosses the boundary
of $D_\Phi$ or of $\Phi(D_\Phi)$ in $Z$, which lies on the cuts of (ii); so these components are cells
(Lemma~\ref{tree:cells}(iii)), and $\Phi$ maps the cells in $D_\Phi$ onto the cells in $\Phi(D_\Phi)$. A cell in $S(Z)$ is
$S(Q)$ and a cell in $T(Z) = C(S(Z))$ is $C(S(Q)) = T(Q)$, with $Q$ a cell inside $Z$.
\end{proof}

% Ledger: §s1022 (4) "The self-similar decomposition" (exact region identity) and (5) "The decomposition, in (X, v)", with audit
% row 5.15 (B is one cell; its oblique edges are cuts) folded in.

The pieces of the zone in the two charts, with their areas in the panel $(G, s)$ (Figure~\ref{fig:tree}(a)):
\begin{center}\small
\begin{tabular}{llll}
\toprule
 & vertices $(e, s)$ & in $(X, v)$ & area \\
\midrule
$Z$ & $(1, 0), (2, 1), (1, 1)$ & $X > 1$, $0 < v < 1$ & $\frac14$ \\
$B$ & $(1, 0), (\frac43, \frac13), (\frac32, 1), (\frac43, 1)$ & parallelogram $(1, 0), (\frac32, 0), (2, 1), (\frac32, 1)$ & $\frac1{12}$ \\
$R(Z)$ & $(1, 0), (\frac43, 1), (1, 1)$ & $1 < X < \frac32$, $v > 2(X - 1)$ & $\frac1{12}$ \\
$T(Z)$ & $(\frac43, \frac13), (\frac32, \frac12), (\frac32, 1)$ & $\frac32 < X < 2$, $v < 2X - 3$ & $\frac1{48}$ \\
$S(Z)$ & $(\frac32, \frac12), (2, 1), (\frac32, 1)$ & $X > 2$ & $\frac1{16}$ \\
\bottomrule
\end{tabular}
\end{center}
The areas add up: $\frac1{12} + \frac1{12} + \frac1{48} + \frac1{16} = \frac14$. Figure~\ref{fig:tree}(b)
draws the first two generations of the tree.

% s1158 referee R5 (user, option 1): the (G, s) vertex paragraph -> the table above (vertices re-checked: (X, v) = images of the
% (e, s) vertices under X = 1/(2 - e), v = 1 - X(1 - s)); Figure (a) relabelled in (e, s) by the keeper, geometry unchanged.
% s1162 referee B15(b) (user: the reduced version): panel (c), the fibre bridge; controls in the keeper (rung (0, 3/5); R W(B) on X0 =
% rescaled W(B) on X1; staying atlas sections ell <= 60 = drawn; exact tiling; wrong theta' fires).
% s1069 (s1065-d (4), second referee B14 (a)): keeper probes/s1069_tg2_tree_fig.py (controls: every drawn W(B) with ell <= 60,
% X <= 6 is an atlas cell with Theorem 1(iii)'s ell, 39 cells; X-range = 1 + W((0, 1)); the four areas).
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig_tree.pdf}
\caption{The tree of Theorem~1. (a) The staying zone $Z = B \sqcup R(Z) \sqcup T(Z) \sqcup S(Z)$ in the panel, in the coordinates $(e, s)$
(Lemma~\ref{tree:decomp}(ii)). (b) The cells $W(B)$ with $|W| \le 2$ in the coordinates $(X, v)$ of the zone, $1 < X < 3$,
darker for shorter words, and the cells with $|W| = 3$ outlined; the wide ones are labelled by $W$ and the Farey edge $W((0, 1))$,
which is its range of $X - 1$ (Theorem~1(ii)). The narrow cells $RRB$, $RTB$, $RSB$ near $X = 1$ and $TSB$, $TTB$, $TRB$ near
$X = \frac53$ have the edges $(0, \frac15)$, $(\frac27, \frac13)$, $(\frac13, \frac25)$ and $(\frac35, \frac23)$, $(\frac23, \frac57)$, $(\frac45, 1)$. The change of coordinates is projective, so the cells are quadrilaterals in
both charts; $S$ is the translation $X \mapsto X + 1$, so the strip $3 < X < 4$ repeats $2 < X < 3$ one generation down.
(c) The rule (R2) read in the panel: on the fibre $X_0 = \frac{13}{10}$ ($\theta = \frac3{10}$), dashed in (b), the section of $B$
is the rung $v < 2\theta$ and the sections of $RB$ and $RTB$ tile the remainder; $v \mapsto (v - 2\theta)/(1 - 2\theta)$ carries
them onto the sections of $B$ and $TB$ on the fibre $X_1 = \frac74$ ($\theta' = \theta/(1 - 2\theta) = \frac34$). At these
rational $\theta$ the partitions $A(\theta)$ and $A(\theta')$ have three cells and two.}
\label{fig:tree}
\end{figure}

\subsection{The theorem}
The closing hit is read off the lattice displacement, which obeys Ralston's rules as integer affine maps.

\begin{lemma}\label{tree:rules}
% CLAIMS: [AK-TIME](n)
Let $u_0$ be a returning start, $(\tau, p)$ its lattice displacement at $\hat\theta$.
\begin{enumerate}
\item[(P)] At $\hat\theta + n$, $n \in \Z$, its displacement is $(\tau, p + n(\tau - 1))$.
\item[(Rung)] If $0 < \theta < \frac12$ and $v < 2\theta$, its displacement at $\theta$ is $(2, 1)$.
\item[(D)] If $0 < \theta < 1$, the start $\frac32 - u_0$ has displacement $(\tau, \tau - p)$ at $1 - \theta$.
\item[(R2)] Let $0 < \theta < \frac12$, $\theta' := \theta/(1 - 2\theta)$ \textup{(}not reduced\textup{)}, and let
$u_0$ lie in the remainder, with collapsed start of displacement $(\tau', p')$ at $\theta'$. Then $(\tau, p) = (\tau' + 2p',
p')$ at $\theta$.
\end{enumerate}
\end{lemma}
% Ledger: cf_width_laws.md §s665c (1) ([AK-TIME], PROVED + AUDITED); the rules are not in T_G I (dropped there as unused, s1055
% comment at lem:timelaw). (R2) needed theta irrational in the proof here (audit row 7.7); s1095-s1096: the proof is [TGIII]
% Lemma A.1 (was [AK26] Lemma 6.1 in s1095, every theta, continuity argument), and the duplicate proof is gone.
% s1097: the lemma is back in [AK26] as Lemma 4.5 (lem:disp); III's appendix renumbered, Prop. A.9 -> A.8.
% s1158: and [AK26]'s s1099 split made it Lemma 5.3 (deposited numbering, tex/ak/ak.aux) -- the cite below is right.

\begin{proof}
The return point lifted into $(\hat\theta, \hat\theta + \frac12]$ is $\hat\theta$ plus the last point $u_{\tau - 1}$ lifted
into $(0, \frac12]$, so $p$ is the integer of the displacement of \cite[\S5]{AK26} (written $\ell$ there), and the start $\frac32 - u_0$ is $1 - v$
in the coordinate $v$. With these identifications the four rules are \cite[Lemma~5.3]{AK26}, which proves (R2) at every $\theta$;
the reason for (R2) is the count of turns after Ralston's rules above.
\end{proof}

\begin{theorem}\label{thm:tree}
% CLAIMS: [TG-ORBIT], [TG-FAREY], [TREE-ELL], [TG-WINDOW]
\begin{enumerate}
\item \textup{(The tree.)} Every word $W$ in the free monoid on $S$, $R$, $T$ is defined on $B$, and $W \mapsto W(B)$ is a
bijection onto the cells inside the staying zone $Z$ above $\frac12$. So these cells form a ternary tree rooted at $B$, and they all stay.
\item \textup{(Farey edges.)} The interval of $X - 1$ swept by $W(B)$ is $W((0, 1))$, with $W$ acting by \eqref{tree:mats}; and
$W \mapsto W((0, 1))$ is a bijection onto the Farey edges $(a/b, c/d) \subset (0, \infty)$ with $b$ and $d$ odd.
\item \textup{(Closing hit.)} For $W = L_1L_2 \cdots L_k$,
\[ \ell(W(B)) = 2(\tau + p - 1), \qquad (\tau, p) := L_1(L_2(\cdots L_k(2, 1))), \]
where $S(\tau, p) := (\tau, p + \tau - 1)$, $R(\tau, p) := (\tau + 2p, p)$ and $T(\tau, p) := (\tau + 2p, \tau + p)$; $(\tau, p)$
is the lattice displacement of $W(B)$ at $X - 1$.
\item \textup{(The window, $\frac14 < G < \frac12$.)} Let $J(e, s) := (2 - e, e - s)$, and let $F$ and $F^*$ be the
quadrilaterals with vertices $(e, s) = (1, 0), (\frac54, \frac14), (\frac43, \frac23), (\frac54, \frac34)$ and $(\frac43,
\frac23), (\frac75, \frac35), (\frac32, 1), (\frac75, 1)$, that is, $F = B \cap \{5e - 6 < s < 2 - e\}$ and $F^* = B \cap \{2 - e < s
< 5e - 6\}$. A
staying cell $P$ inside $\frac14 < G < \frac12$ has $J(P)$ equal to exactly one of
\begin{enumerate}
\item[(a)] $W(B)$ with $W = USV$, $U \in \{R, T\}^*$ containing an odd number of $T$'s, $V$ any word;
\item[(b)] $W(F)$ with $W \in \{R, T\}^*$ containing an even number of $T$'s;
\item[(c)] $W(F^*)$ with $W \in \{R, T\}^*$ containing an odd number of $T$'s;
\end{enumerate}
and each of these is $J(P)$ for a staying cell $P$ inside $\frac14 < G < \frac12$. In all three cases $\ell(P) = \ell(W(B)) + 2 =
2(\tau + p)$, with $(\tau, p)$ as in \textup{(iii)}, and the interval of $1/(2G) - 1$ swept by $P$ is $W((0, 1))$, $W((0,
\frac12))$, $W((\frac12, 1))$ respectively.
\item \textup{(Every staying cell.)}
% CLAIMS: [STAY-ALL]
% s1157 referee R1 (user: option 1): the classification the title states. Exact check data/scratch/s1157/referee/staying_everywhere.py.
Every staying cell of the atlas is a cell $W(B)$ of \textup{(i)}, a cell $P$ of \textup{(iv)}, or the cell $L_1 := \{4G - 1 < s <
4G\}$, which closes at hit $2$.
\end{enumerate}
\end{theorem}
% (i) = [TG-ORBIT] + [TG-FAREY] cells half; (ii) = [TG-FAREY]; (iii) = [TREE-ELL] (§s1022 (7), audit block IV; s1063 full
% audit 0 F 0 G); (iv) = [TG-WINDOW] (§s1022 (8)).
% Checked here (data/scratch/s1062/tree/check.py, exact T_G at each polygon's centroid): (iii) on all 121 words of length <= 4;
% (iv) on 43 cells (words in {R,T}^* of length <= 3 on F/F*, and USV with |U| <= 3, |V| <= 1).

\emph{Idea.} By Lemma~\ref{tree:zone} the cells of the zone are, fibre by fibre, the cells of one Aaronson--Keane partition, and
Ralston's rules generate that partition by emitting a rung and passing to the remainder. Read in the panel
(Figure~\ref{fig:tree}(c)), the rung is $B$ and the
passage to the remainder is one of $S$, $R$, $T$, according to whether the rule applied is (P), (R2) or (D) after (R2). So every
cell descends to $B$ along a unique word, the return time dropping at every inverse of $R$ or $T$ and the strip index at every
inverse of $S$. The maps
act on $X - 1$ by integer matrices that preserve the parity of denominators, which gives the Farey edges, and on the lattice
displacement by the rules of Lemma~\ref{tree:rules}, which gives the closing hit. Below $\frac12$ the reflection $J$ carries the
leg of $G$ to the leg of $1 - G$ with the same walk, cut by a window and an exit line, and the rules carry the window and the exit
line along the tree.

% s1163 referee B6 (user, option 1): what could fail in the gluing, where each failure is ruled out, and an example below 1/2.
\emph{What could fail.} The rules act on each fibre in a form that depends on the rotation: (R2) for $\hat\theta < \frac12$, (D)
after (R2) for $\frac12 < \hat\theta < 1$, and (P) for $\hat\theta > 1$. So in the panel each form has its own region, $R(Z)$,
$T(Z)$, $S(Z)$, and the regions meet along lines. A cell could cross such a line and be cut into pieces carried by different
maps, and the fibre cells of one word could fall into several polygons; $B$ is the test case, the rung for $\hat\theta < \frac12$
and the rung flipped by (D) for $\hat\theta > \frac12$. Neither happens. The boundaries of the regions are the oblique edges of
$B$, which are cuts on every fibre, and the line $X = 2$, on which no launch closes (Lemmas~\ref{tree:decomp}(ii),
\ref{tree:cells}(i)); and $B$ is one polygon because at $\hat\theta = \frac12$ the rung is the whole fibre
(Lemma~\ref{tree:decomp}(i)). These checks rest on Lemma~\ref{tree:zone}, which identifies the cuts of $T_G$ on $Z$ with those of
the walk; once it is in place the gluing is short, and part (i) is \cite[Lemma~2.1]{AK26} read in the panel. Below $\frac12$ the
fibre data do not glue unchanged: there a staying cell is cut out by the window and the exit line as well as by the walk, and
$J^{-1}(B)$ is not a staying cell, while its pieces $J^{-1}(F)$ and $J^{-1}(F^*)$ are (part (iv)).

\begin{proof}[Proof of \textup{(i)}]
$S$ and $R$ are defined on $Z$ and $C$ on $S(Z)$, so $T = C \circ S$ is defined on $Z$, and every word in $S$, $R$, $T$ maps $Z$
into $Z$; by Lemma~\ref{tree:decomp}(i), (iii) each $W(B)$ is a cell inside $Z$. \emph{Injective:} $B$ lies in none of the
disjoint regions $S(Z)$, $R(Z)$, $T(Z)$ (Lemma~\ref{tree:decomp}(ii)), so for $W$ non-empty $W(B)$ lies in the region of the
first letter of $W$; if $W(B) = W'(B)$ the first letters agree, and they cancel as the maps are injective. \emph{Surjective:}
order the cells inside $Z$ by $(\tau, \lfloor X \rfloor)$ lexicographically; both are constant on a cell
(Lemma~\ref{tree:cells}), and the order is well founded. A cell $P \ne B$ lies in one region, and is $\Phi(Q)$ for the map $\Phi
\in \{S, R, T\}$ of that region and a cell $Q$ (Lemma~\ref{tree:decomp}(iii)); $S$ keeps $\tau$ and raises $\lfloor X \rfloor$, while
$R$ and $T$ raise $\tau$ (Lemma~\ref{tree:maps}). So $Q$ precedes $P$, and the descent ends, necessarily at $B$, the only cell in
no region; reading it backwards writes $P$ as $W(B)$. The cells stay by Lemma~\ref{tree:zone}.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}]
Each map is fibred over $X - 1$, acting by \eqref{tree:mats}, and $B$ sweeps $X - 1 \in (0, 1)$; so $W(B)$ sweeps $W((0, 1))$.
The matrices \eqref{tree:mats} lie in $GL_2(\Z)$, so they carry Farey edges to Farey edges, and their lower rows are $\equiv (0,
1) \pmod 2$, so they and their inverses preserve the parity of denominators; hence each $W((0, 1))$ is an odd--odd edge. They
carry $(0, \infty)$ onto $(1, \infty)$, $(0, \frac12)$, $(\frac12, 1)$, which are disjoint and none of which contains the edge $(0, 1)$.

Every odd--odd edge $E \ne (0, 1)$ in $(0, \infty)$ lies in exactly one of these three. Indeed, Farey edges do not cross, so $E$
does not cross $(0, 1)$, $(1, \infty)$, $(0, \frac12)$, $(\frac12, 1)$; an edge $(0, c/d)$ has $c = 1$, so it lies in $(0, 1]$;
and an odd--odd edge has no end point at $\frac12$ or $\infty$. The preimage of $E$ under the corresponding map is again an
odd--odd edge in $(0, \infty)$, with finite end points (the only infinite preimages come from $\infty = S(\infty)$ and $\frac12 =
R(\infty) = T(\infty)$). Its height $h := a + b + c + d$, for $E = (a/b, c/d)$, drops strictly: by $b + d$ under $S^{-1}$, by
$2(a + c) > 0$ under $R^{-1}$, and from $a + b$ to $a$ at each end point under $T^{-1}$, which sends $(a, b)$ to $(b - a, 2a -
b)$, both non-negative on $(\frac12, 1]$. So the descent ends, and only at $(0, 1)$. This gives surjectivity; injectivity is the
same peeling of first letters as in (i).
\end{proof}
% Ledger: §s1022 (6) "Edges <-> words" (audit row 6.10 repaired: T^{-1} per end point). Checked there on all 76 odd-odd edges in
% (0, 4) with denominators <= 9.

\begin{proof}[Proof of \textup{(iii)}]
By induction on $k$; for $k = 0$, $B$ has displacement $(2, 1)$ (Lemma~\ref{tree:decomp}(i)). Let $W = L_1W'$, so $W(B) =
L_1(W'(B))$, and let $(\tau', p')$ be the displacement of $W'(B)$ at its $\hat\theta' = X - 1$. By Lemma~\ref{tree:maps} the map
$L_1$ carries each fibre cell of $W'(B)$ onto a fibre cell of $W(B)$ by the rules listed there, and the displacement follows
Lemma~\ref{tree:rules}. For $S$, $\hat\theta = \hat\theta' + 1$, and (P) gives $(\tau', p' + \tau' - 1)$. For $R$, $\hat\theta =
\hat\theta'/(1 + 2\hat\theta') \in (0, \frac12)$ and the remainder carries the walk at the unreduced $\hat\theta'$, so (R2) gives
$(\tau' + 2p', p')$. For $T$, $1 - \hat\theta = \hat\theta'/(1 + 2\hat\theta')$: (R2) at $1 - \hat\theta$ gives $(\tau' + 2p',
p')$, and (D) then gives $(\tau' + 2p', \tau' + p')$. Finally
$\ell = 2(\tau + p - 1)$ by Lemma~\ref{tree:cells}(ii).
\end{proof}
% s1157 referee R18: the 'stated at irrational theta ... cell by cell' sentence removed ([AK26, Lemma 5.3] proves (R2) at every theta).
% Ledger: §s1022 (7) Derivation, with audit 7.7 (R2 cell by cell) and 7.11 (ell = 2(N + 1), the fold at T-step 2N + 1) repaired.

\begin{remark}[Examples]\label{tree:ex}
$T(B)$ is the quadrilateral with vertices $(e, s) = (\frac32, 1)$, $(\frac{10}7, \frac57)$, $(\frac75, \frac25)$, $(\frac{10}7,
\frac37)$, swept over $X - 1 \in T((0, 1)) = (\frac23, 1)$, with displacement $T(2, 1) = (4, 3)$ and closing hit $12$; $RS(B)$ has
vertices $(\frac54, \frac34)$, $(\frac{14}{11}, \frac9{11})$, $(\frac97, 1)$, $(\frac{14}{11}, 1)$, over $(\frac13, \frac25)$, with
displacement $(6, 2)$ and closing hit $14$. Along the three rays: $\ell(S^n(B)) = 4 + 2n$; $\ell(R^n(B)) = 4 + 4n$; and $\ell(T^n(B)) = 4, 12, 32, 80, \dots$, with $x_{n+1}
= 2x_n + x_{n-1} + 4$, the roots $1 \pm \sqrt2$ being the eigenvalues of $T$.
\end{remark}
% Ledger: §s1022 (7) Examples. Vertices, edges and ell recomputed (data/scratch/s1062/tree/check.py) and checked against exact T_G
% orbits at the centroids.

% s1161 referee B20 (user, option 1): Remark 'No formula in the edge' cut (a negative, unused); its content stays in the ledger:
% Ledger: §s1022 (7) "Why no edge formula exists" (audit 7.16 FALSE repaired: not word reversal). The six-word check is exact
% linear algebra (oriented edge / matrix entries: rank 4 vs 5, data/scratch/s1062/tree/check3.py); the ledger's least-squares
% figures (70/296, residual 21.3) are measured and omitted.

For (iv) we carry a window and an exit label along the rules. For $\theta \in \R$ put $\Omega(\theta) := \{v \in [0, 1) : v \le 1
- \theta\}$, empty if $\theta > 1$ (this is the window $\mathcal W(\theta)$ of \cite[\S4]{AK26}), and say that a returning start has \emph{label
$E$} at $\theta$ if its last point satisfies $u_{\tau - 1} > (1 - \theta)/2$; for $\theta \ge 1$ every start has label $E$.

\begin{lemma}\label{tree:window}
% CLAIMS: [AK-LADDER-LU](n)
Off countable sets:
\begin{enumerate}
\item[(R2)] Let $0 < \theta < \frac12$ and $\theta' = \theta/(1 - 2\theta)$, not reduced. The map $v \mapsto (v - 2\theta)/(1 -
2\theta)$ carries $\Omega(\theta) \cap [2\theta, 1)$ onto $\Omega(\theta')$, its complement in $[2\theta, 1)$ onto the complement of
$\Omega(\theta')$, and the starts with label $E$ at $\theta$ onto those with label $E$ at $\theta'$.
\item[(D)] The map $v \mapsto 1 - v$ carries $\Omega(\theta)$ onto the complement of $\Omega(1 - \theta)$, and label $E$ at
$\theta$ onto its negation at $1 - \theta$.
\end{enumerate}
\end{lemma}
% Ledger: cf_width_laws.md §s665 (2) (covariance lemma, audited audits/s665_audit.md). The window half is [TGI, Lemma A.2]; the
% label half was dropped from T_G I (unused there) and is transcribed here.

\begin{proof}
The windows are \cite[Lemma~4.1]{AK26}. (R2): by the proof of \cite[Lemma~2.1]{AK26} the original walk returns one step after the
collapsed walk, whose last point is $u_c \in (0, \frac12 - \theta]$; so $u_{\tau - 1} = u_c + \theta$, and the normalized
collapsed last point is $u' = u_c/(1 - 2\theta)$. Then $u_c + \theta > (1 - \theta)/2$ if and only if $u' > (1 - 3\theta)/(2(1 -
2\theta)) = (1 - \theta')/2$. (D): $\jmath(u) = \frac32 - u$ sends the last point $u$ to $\frac12 - u \pmod 1$, and $u > (1 -
\theta)/2$ if and only if $\frac12 - u < \theta/2 = (1 - (1 - \theta))/2$.
\end{proof}

\begin{proof}[Proof of \textup{(iv)}]
\emph{Pointwise.} Let $\frac14 < G < \frac12$, $\theta := 1/(2G) - 1 \in (0, 1)$, $G' := 1 - G \in (\frac12, \frac34)$; then $X
= 1/(2G) = 1 + \theta$ at $G'$, a fibre of the \emph{first strip} $1 < X < 2$. At $G$, by \cite[Lemma~3.1(iv),(v)]{TGII} with
$1/(2G) = 1 + \theta$: a launch $s > 4G - 1$ folds at once (these form the cell with vertices $(e, s) = (0, 0), (\frac12, 0),
(1, 1), (\frac12, 1)$, which crosses $G = \frac14$ and is not inside $(\frac14, \frac12)$); a launch $s \in (0, 4G - 1)$ follows
the walk of $A(\theta)$ from the start with $v = 1 - \theta - s/(2G) \in \Omega(\theta)$, and at its return it climbs if it has
label $E$ ($u_{\tau - 1} > 1 - 1/(4G) = (1 - \theta)/2$) and folds otherwise; the itineraries up to the stop are the cells of
$A(\theta)$ in $\Omega(\theta)$, refined by the exit cut. A folding launch makes $N = p_{1/(2G)}(u_0)$ steps of the walk
\cite[Lemma~3.2]{TGII}, two steps of $T_G$ each, and one step after the landing the orbit is on the fold
\cite[Lemma~3.1(i)]{TGII}, so $\ell = 2N + 2$. At $G'$, by Lemma~\ref{tree:zone} the launch $s' := 2G - s$ has $v' = (s' - 2G' + 1)/(2G)
= (4G - 1 - s)/(2G) = v$, the same start $u_0$, and the same unreduced rotation number $X = 1/(2G)$; so the same $\tau$, word and
$p_X(u_0)$, and $\ell' = 2p_X(u_0) = \ell - 2$. The map $s \mapsto s'$ is the section of $J$, and $J$ maps $\{s > 0\}$ onto
$\Omega := \{s' < 2 - e'\}$, which in the coordinates of the first strip is $\{v \le 1 - \hat\theta\} = \Omega(\hat\theta)$. So a
staying launch of $G$ corresponds under $J$ to a launch of $Z \cap \Omega$ at $G'$ without label $E$, with the same walk.

\emph{Cells.} On a cell $P$ of the first strip the walk, hence $\tau$ and the lifts, are constant (Lemma~\ref{tree:cells}). The
last point $u_{\tau - 1} = 1 - v/2 + (\tau - 1)\hat\theta - p_{\tau-1}$ is affine in $(\hat\theta, v)$, and $(\hat\theta, v) =
((e - 1)/(2 - e), (s - e + 1)/(2 - e))$ is a projective chart, so the part of $P$ with label $E$ and $\Omega \cap P$ are half-planes
of $P$. Let $F(P)$ be the set of points of $P \cap \Omega$ without label $E$, and $F^*(P)$ the set of points of $P \setminus
\Omega$ with label $E$.
$F(P)$ is convex; its boundary lies on the edges of $P$ (cuts), on $s' = 2 - e'$ ($J$ of the panel edge $s = 0$) and on the exit
line, which is a cut; the walk and the fold are constant on it. Hence the staying cells inside $(\frac14, \frac12)$ are exactly the
non-empty sets $J^{-1}(F(P))$, $P$ a cell of the first strip, and $\ell(J^{-1}F(P)) = \ell(P) + 2$.

\emph{Transport.} Read $\Omega$ and the label at the unreduced $\hat\theta = X - 1$ of each cell $P \subset Z$, and define $F(P)$,
$F^*(P)$ as above; when $X > 2$, $\hat\theta > 1$, so $\Omega = \emptyset$ and every start has label $E$. By
Lemmas~\ref{tree:maps} and~\ref{tree:window}, $R$, which is (R2) from the unreduced $\hat\theta$, preserves the window and the label,
and $T$, which is (D) after (R2), exchanges the window with its complement and the label with its negation. So for every cell $P
\subset Z$:
\begin{gather*} F(RP) = R(F(P)), \qquad F(TP) = T(F^*(P)), \qquad F(SP) = \emptyset, \\ F^*(RP) = R(F^*(P)), \qquad F^*(TP) =
T(F(P)), \qquad F^*(SP) = SP. \end{gather*}
For $B$, $F(B) = F$ and $F^*(B) = F^*$: on all of $B$ the last point is $u_1 = \hat\theta - v/2$, so label $E$ is $v < 3\hat\theta
- 1$, i.e.\ $s < 5e - 6$, and $\Omega$ is $s < 2 - e$; both pieces are non-empty.

\emph{Conclusion.} By (i) a cell of the first strip is $W(B)$ with $W$ not starting with $S$, since $S(Z) = \{X > 2\}$. If $W = USV$
with $U \in \{R, T\}^*$, then $F(W(B))$ is $U$ applied to $F(SV(B)) = \emptyset$ or to $F^*(SV(B)) = SV(B)$, according as the
number of $T$'s in $U$ is even or odd: case (a), or empty. If $W \in \{R, T\}^*$, then $F(W(B))$ is $W(F)$ or $W(F^*)$ according to
the same parity: cases (b), (c). These sets are non-empty and the maps are injective, so each is $J$ of a staying cell; the cases
are disjoint because their hosts $W(B)$ are distinct (i). The closing hit is $\ell(W(B)) + 2$, which is $2(\tau + p)$ by (iii).
Each map is fibred over $X - 1$, which is $1/(2G) - 1$ on the side of $G$; $F$ sweeps $(0, \frac12)$ and $F^*$ sweeps $(\frac12,
1)$, so $W(F)$ sweeps $W((0, \frac12))$ and $W(F^*)$ sweeps $W((\frac12, 1))$.
\end{proof}
% Ledger: §s1022 (8) Pointwise / Cells / Transport, audited (audits/s1023_audit_tg_orbit.md V: 1 FALSE, in the window-class
% corollary 8.17, not used here). The ell = 2(N + 1) step at G < 1/2 is §s663 (2) ("the fold at T-step 2N + 1"), written here
% from [TGI, Lemma A.5(i), A.6].

Since $W \in GL_2(\Z)$ preserves mediants, $W((0, \frac12))$ and $W((\frac12, 1))$ are the two halves of the odd--odd edge $W((0,
1))$, cut at its even-denominator mediant $W(\frac12)$: the cells of (b) and (c) sweep odd--even edges. For example $J^{-1}(F)$ is
the cell with vertices $(e, s) = (\frac23, 0), (\frac34, 0), (1, 1), (\frac34, \frac12)$, over $\frac13 < G < \frac12$, which
closes at hit $6$; and the cells $J^{-1}(TR^k(F^*))$, $k \ge 0$, close at hits $14 + 8k$ and accumulate at $G = \frac14$, since
$TR^k((\frac12, 1))$ shrinks to the point $T(0) = 1$ (Figure~\ref{fig:window}).

% s1158 referee R10 (user, option 1): keeper probes/s1158_tgIV_window_fig.py (controls: all 25 drawn cells are staying cells of the
% exact atlas engine/tg_atlas on 1/2 < e < 1 with ell = ell(W(B)) + 2; parity reversed fails on 15/15 words).
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig_window.pdf}
\caption{The window of Theorem~\ref{thm:tree}(iv). (a) The base cell $B$ in $(e, s)$, cut by the line $s = 2 - e$ (dashed) and
the line $s = 5e - 6$ (dotted, along the edges of $F$ and $F^*$) into $F$, $F^*$ and the rest of $B$. (b) Staying cells on $\frac14
< G < \frac12$, in $(e, s)$: the cells $J^{-1}(X)$ of cases (a), (b), (c), each labelled by $X$, with words of length at most $3$, darker for shorter
words, and the cells $J^{-1}(TR^k(F^*))$, $k \le 6$, which accumulate at $e = \frac12$ (inset: $\frac12 < e < 0.61$ magnified).}
\label{fig:window}
\end{figure}

\begin{proof}[Proof of \textup{(v)}]
Let $G < \frac12$. Then $s/2 - G \in (-\frac12, \frac12)$, so the first step is $(0, s/2) \mapsto (1, y_1)$ with $y_1 = s/2 - 2G$. If
$y_1 > 0$, the state $(1, y_1)$ is not on the fold (that needs $1 = -\sgn y_1$) and the next step goes to level $2$: the launch does
not stay. If $-\frac12 < y_1 < 0$, i.e.\ $4G - 1 < s < 4G$, then $T_G(1, y_1) = (0, 2\langle y_1\rangle - y_1) = (0, y_1) = (-1 - \sgn
y_1, y_1)$, so $(1, y_1)$ is on the fold: these launches close at hit $2$ with one itinerary. No other launch closes at hit $2$:
for $G > \frac12$ and $s > 2G - 1$, $y_1 = s/2 - 2G < -\frac12$ is not on the fold, and for $s < 2G - 1$ see below. So $L_1$ is one cell. Let $G > \frac12$ and $s < 2G - 1$. Then $s/2 - G \in (-1, -\frac12)$, so $y_1 = 2(s/2 - G + 1) - s/2 =
s/2 + 2(1 - G) > 0$, and as before the launch climbs to level $2$ before it closes. So, off the lines $G = \frac12$ and
$s = 2G - 1$, a launch of a staying cell lies in $Z$, in $L_1$, or in $\frac14 < G < \frac12$ (where $4G - 1 > 0$). Let $P \neq L_1$ be a staying
cell. It is disjoint from $L_1$, and so contains no launch with $G < \frac14$, where $4G - 1 < 0$ and a launch of a staying cell lies in
$L_1$. If $P$ meets $G > \frac12$, it meets $Z$, so $P \subset Z$ (Lemma~\ref{tree:cells}(i)) and $P$ is a cell $W(B)$ by (i).
Otherwise, $P$ being open, $P$ lies inside $\frac14 < G < \frac12$, and (iv) applies.
\end{proof}

% Ledger: §s1022 (8) "What it explains" (the cusp fans into G = 1/4). The k <= 3 cells re-checked with exact T_G orbits
% (data/scratch/s1062/tree/check2.py: ell = 14, 22, 30, 38).

% s1159 referee R17 (user, option 2): old Section 2.5 (Token words, Prop 2.19 = [TOK-ROT], [TREE-SUBST]) moved to tex/tgt
% Appendix A, its only consumer; it was the last numbered item of Section 2, so no number here moves.
% s1161 referee B12 (e) (user): the token-words pointer to [TGT, App. A] cut; IV uses no tokens.

\subsection{Level-2 Farey arithmetic}

\begin{remark}[The group, and Romik's map]\label{tree:gamma}
% s1158 referee R12 (user, option 1): the one home of 'odd-odd edges = one Gamma_0(2)-orbit'; the Romik paragraph folded in.
% CLAIMS: [PANEL-GROUP-TREE](n)
The odd--odd Farey edges form one orbit of $\Gamma_0(2)$, that of the edge $(0, 1)$. This is standard (conjugated by $z \mapsto
z/(z + 1)$, which carries the theta group onto $\Gamma_0(2)$ and the edge $(0, \infty)$ onto $(0, 1)$, it is the statement in
\cite[\S1]{SW16} that the Farey edges avoiding the fractions with odd numerator and denominator are one orbit of the theta group):
reduce a Farey fraction
$a/b$ to the point $(a : b)$ of $\mathbb P^1(\mathbb F_2) = \{0, 1, \infty\}$; an edge reduces to two distinct points, and it is
odd--odd exactly when neither is $\infty$. $PSL_2(\Z)$ is transitive on the edges, and an element carrying $(0, 1)$ to an odd--odd
edge permutes $\{0, 1\}$ modulo $2$, so it fixes $\infty$ modulo $2$, i.e.\ lies in $\Gamma_0(2)$; and $\Gamma_0(2)$, which fixes
$\infty$ modulo $2$, preserves the odd--odd edges. So Theorem~\ref{thm:tree}(ii) says that the cells of the staying zone are the
edges of this orbit that lie in $(0, \infty)$, the cell $W(B)$ sitting at $W((0, 1))$; $S$ and $R$ lie in $\Gamma_0(2)$ (they
generate it), and $T$, of determinant $-1$, reverses orientation. Dually the cells are the edges of a tree whose vertices are the
even-denominator cusps and $\infty$; for instance the cells $R^k(B)$ sweep $(0, 1/(2k + 1))$ and form a ray $\infty, \frac12,
\frac14, \frac16, \dots$ into the odd cusp $0$ (Figure~\ref{fig:farey}).
% Ledger: §s1022 (4) "The orbit is the Farey tessellation's odd edges" (standard; the ledger's reason: Gamma_0(2) has index 3 and
% contains the edge's swap [[1, -1], [2, -1]]); the P^1(F_2) argument is the drafter's standard justification; "S, R generate
% Gamma_0(2)": cf_width_laws.md §s664 (5) (standard). The ray: §s1022 (4) (R R R ... at theta = 0, (0, 1/(2k+1))).

\emph{Romik's map.} As a tree of maps, Theorem~\ref{thm:tree}(i)--(ii) is classical. In $x := 1 - 1/X = 2G - 1$ the maps
\eqref{tree:mats} become
\[ S : x \mapsto \frac{1}{2 - x}, \qquad R : x \mapsto \frac{x}{1 + 2x}, \qquad T : x \mapsto \frac{1}{2 + x}, \]
the three inverse branches of Romik's map \cite{Rom08}; on $x = n/m$ they are Berggren's maps $(m, n) \mapsto (2m - n, m)$, $(m +
2n, n)$, $(2m + n, m)$ on the Euclid parameters of the primitive Pythagorean triples $(m^2 - n^2, 2mn, m^2 + n^2)$
\cite{Ber34, Bar63, Hal70}. The coincidence is arithmetic, not geometric: nothing in the right triangles of the billiard corresponds
to a Pythagorean triangle. The map $\hat\theta \mapsto x = \hat\theta/(1 +
\hat\theta)$ sends a fraction $a/b$ to $a/(a + b)$, so the odd--odd edge $W((0, 1))$ of Theorem~\ref{thm:tree}(ii) becomes a Farey
edge in $(0, \frac12)$ whose two end points $n/m$ have $n$ and $m$ of opposite parity --- the Euclid parameters --- and one of them
is $W(\frac12)$: the orbit above, in another coordinate. Any renormalization that lives on the
Farey tree with this parity condition meets Romik's map; the walk meets it because its increments $\pm1$ split the circle into
halves. The even continued fraction map, which drives the companion paper \cite{TGVI}, is a jump transformation of Romik's map
\cite{KLL22}. What Theorem~\ref{thm:tree} adds is that these maps, with their cocycles in $s$, generate the cells of $T_G$, and the
closing hits (iii); the lattice displacement $(\tau, p)$ of (iii) is a different cocycle from the Euclid pair (for $W = S$ it is
$(2, 2)$, the pair $(m, n) = (3, 2)$).
\end{remark}

% s1158 referee R13 (user, option 1): keeper probes/s1158_tgIV_farey_fig.py (controls: the 147 odd-odd Farey edges in (0, 3) with
% denominators <= 15 are exactly the edges W((0, 1)) there, each once; every dual vertex has even denominator or is infinity).
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig_farey.pdf}
\caption{Theorem~\ref{thm:tree}(ii) and Remark~\ref{tree:gamma} on $0 < X - 1 < 3$. Grey: the Farey tessellation (edges with
denominators at most $8$). Blue: the odd--odd edges $W((0, 1))$ for $|W| \le 3$, thicker for shorter words, some labelled by the
cell $W(B)$ that sweeps them. Orange: the dual tree, whose vertices are the even-denominator cusps and $\infty$; the dual edge of
$W(B)$ (dashed) joins the third vertices of the two Farey triangles on either side of $W((0, 1))$, and is vertical when one of them
is $\infty$. The strip $1 < X - 1 < 2$ is the image of $0 < X - 1 < 1$ under $S$.}
\label{fig:farey}
\end{figure}
% s1071 (user): reframed as level-2 arithmetic, not geometry (was "So the cell W(B) corresponds to the triple ... and B to (3,4,5)").
% Checked: x-edges W((0,1/2)) are Farey edges with both ends of opposite parity, 1093/1093 words of length <= 6 (main thread);
% (tau,p) vs (m,n): tau = m on 8/121 words of length <= 4.
% s1068 (s1065-b, [LIT-064] (1)): maps re-derived by hand from (tree:mats) with x = theta-hat/(1 + theta-hat) (X - 1 = theta-hat);
% Berggren on x = n/m by hand; s1065 romik_check.py 3000/3000. SW16 conjugation: phi = [[1,0],[1,1]] sends the mod-2 class 1
% to infinity, so phi Theta phi^-1 = stabilizer of infinity mod 2 = Gamma_0(2); phi(0) = 0, phi(infinity) = 1.
% s1064 referee R7 (b): the group section folded in here; (iii) is new (s1064, audit audits/s1064_audit_group_tree.md).

% s1164 referee C6 (user, option 1): Section 2.5 promoted to its own section, the proof of Theorem 4 (old Props 2.10-2.14 -> 3.1-3.5;
% old Sections 3-5 -> 4-6; no number cited by a companion by hand moves: they cite 2.1, 2.4(i), 2.6, (2.1), 2.1-2.2, Figure 2).
\section{Areas and the closing hit}\label{sec:areas}

This section proves Theorem~4. The tree maps act on $e$ by integer Möbius maps, which gives the area of every cell
(Proposition~\ref{tree:areas}); summing the areas by the denominator of the cell gives the cells as the fractions with odd
denominator and the tail of the closing hit (Proposition~\ref{tree:tail}); and the constant term (Proposition~\ref{tree:const})
needs where the closing hit falls in its window, a defect read along the tree (Lemma~\ref{tree:defect}) and averaged by an integral
for the even continued fraction map (Lemma~\ref{tree:ecf}).

\begin{proposition}[Cell areas]\label{tree:areas}
% CLAIMS: [TG-CELL-AREA]
On $e = 2G$ the maps $S$, $R$, $T$ act by the Möbius maps of the integer matrices
$\begin{psmallmatrix} -1 & 4 \\ -1 & 3 \end{psmallmatrix}$, $\begin{psmallmatrix} 3 & -2 \\ 2 & -1 \end{psmallmatrix}$,
$\begin{psmallmatrix} 1 & 2 \\ 1 & 1 \end{psmallmatrix}$, of determinants $1$, $1$, $-1$ (not the matrices \eqref{tree:mats}, which act
on $\hat\theta$). For a word $W$ in $S$, $R$, $T$ let $(c, d)$ be the bottom row of the product of these matrices in the order of the
letters. Then
\begin{equation}\label{tree:area}
\operatorname{area} W(B) = \frac1{2h_0h_1(h_0 + h_1)}, \qquad h_0 := |c + d|, \quad h_1 := |3c + 2d|,
\end{equation}
and the two ends of $W(B)$ in $G$ are fractions in lowest terms with denominators $2h_0$ and $2h_1$.
\end{proposition}
For instance $B$, $S(B)$ and $S^2(B)$ have areas $\frac1{12}$, $\frac1{60}$ and $\frac1{168}$.
\begin{proof}
Each map is projective, $s' = (\alpha e + \beta s + \gamma)/(ce + d)$ with the denominator of its action on $e$, so $W$ maps segments
to segments and vertical segments to vertical segments, and, as these denominators compose, scales the latter by $1/|c_W e + d_W|$.
Each map sends $[1, 2]$ into itself and has no pole there, so neither has $W$ on $[1, \frac32]$. The base cell is the union of two
triangles on the vertical side $\{\frac43\} \times [\frac13, 1]$ in $(e, s)$, of length $\frac23$, with apexes at $e = 1$ and
$e = \frac32$. So $W(B)$ is two triangles on a vertical side of length $\frac23/|\frac43c + d| = 2/(h_0 + h_1)$ (the terms of
$4c + 3d = (c + d) + (3c + 2d)$ have one sign, there being no pole between $1$ and $\frac32$), with apexes at $W(1)$ and
$W(\frac32)$, and $|W(\frac32) - W(1)| = 1/(h_0h_1)$ as the determinant is $\pm1$; halve for $G = e/2$. For the denominators:
$(1, 1)$ and $(3, 2)$ are primitive, and all three matrices are $\equiv \begin{psmallmatrix} 1 & 0 \\ \ast & 1 \end{psmallmatrix}
\pmod 2$, so the top row of the matrix of $W$ is odd, even.
\end{proof}
Summed over the cells that close after hit $\ell$, \eqref{tree:area} gives the tail of the closing hit on $Z$.

\begin{proposition}[The closing hit on $Z$]\label{tree:tail}
% CLAIMS: [TG-ZTAIL-LAW]
% s1160 (user: close s1074-a before the deposit). Ledger general_triangles.md §s1160d; audit audits/s1160_audit_ztail_law.md
% (57 rows, 0 F in the proof; GAP 'cells fill Z' repaired by the exact total area in (ii)).
% Keeper probes/s1160_ztail_proof_check.py (window on all 29 524 words of length <= 9; bijection; total area 1/4; control fires).
For a word $W$ let $h_0$, $h_1$ be as in \eqref{tree:area}, so that $2h_0$, $2h_1$ are the denominators of the ends of $W(B)$ in $G$.
\begin{enumerate}
\item $\max(h_0, h_1) \le \frac12\ell(W(B)) \le h_0 + h_1 - 1$.
\item Send a cell $W(B)$ inside $Z$ to $G = \frac12 e$, where $e$ is the mediant of the ends of $W(B)$ in $e$. This is a bijection onto the fractions $k/h \in
(\frac12, 1)$ in lowest terms with $h$ odd; then $h = h_0 + h_1$, and for each odd $h \ge 3$ the pairs $\{h_0, h_1\}$ of the cells with
this $h$ are the $\frac12\varphi(h)$ pairs $\{q, h - q\}$, $\gcd(q, h) = 1$, each once. The areas of the cells inside $Z$ sum to
$\frac14$, the area of $Z$. (That the cells cover $Z$ up to a null set also follows from the recurrence of the walk at irrational $\theta$
\cite{AK} and Fubini's theorem; the content here is the exact identity.)
\item The cells inside $Z$ that close after hit $\Lambda$ have area $(4/\pi^2)\log \Lambda/\Lambda + O(1/\Lambda)$. Equivalently, the closing hit $\ell$ of a
launch uniformly distributed on $Z$ has the tail $\Pr(\ell > \Lambda) = (16/\pi^2)\log \Lambda/\Lambda + O(1/\Lambda)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $n_i/m_i$ ($i = 0, 1$) be the ends $W(0)$, $W(1)$ of the edge $W((0, 1))$ in lowest terms. In $e = (2\hat\theta + 1)/(\hat\theta
+ 1)$, a map of determinant $1$, the end $n_i/m_i$ has denominator $n_i + m_i$, so $\{h_0, h_1\} = \{n_0 + m_0, n_1 + m_1\}$. Put
$\delta_u := m_0 + m_1 - (\tau - 1)$ and $\delta_p := n_0 + n_1 - p$, with $(\tau, p)$ as in Theorem~\ref{thm:tree}(iii); then $h_0 +
h_1 - \frac12\ell = \delta_u + \delta_p$. We show $1 \le \delta_u \le \min(m_0, m_1)$ and $0 \le \delta_p \le \min(n_0, n_1)$, which
gives (i). For $B$, the ends are $\frac01$, $\frac11$ and $(\tau, p) = (2, 1)$, so $(\delta_u, \delta_p) = (1, 0)$. Passing from $W$ to
$LW$, the letter $L$ acts on the ends and on $(\tau, p)$ from outside: on an end by $(n, m) \mapsto (n + m, m)$, $(n, 2n + m)$, $(n + m,
2n + m)$ for $S$, $R$, $T$ \eqref{tree:mats}, and so, by the rules of Theorem~\ref{thm:tree}(iii), on $(\delta_u, \delta_p)$ by
\[ S: (\delta_u, \delta_p + \delta_u), \qquad R: (\delta_u + 2\delta_p, \delta_p), \qquad T: (\delta_u + 2\delta_p, \delta_p + \delta_u
- 1). \]
The lower bounds persist ($T$ uses $\delta_u \ge 1$), and so do the upper ones, end by end: for $S$, $\delta_u \le m$ and $\delta_p +
\delta_u \le n + m$; for $R$, $\delta_u + 2\delta_p \le 2n + m$ and $\delta_p \le n$; for $T$, $\delta_u + 2\delta_p \le 2n + m$ and
$\delta_p + \delta_u - 1 \le n + m$.

(ii) By Theorem~\ref{thm:tree}(i), (ii) the cells are the odd--odd edges in $(0, \infty)$. Every fraction in $(0, \infty)$ is the
mediant of exactly one Farey edge, and an edge $(a/b, c/d)$ has $b$ and $d$ odd if and only if its mediant $(a + c)/(b + d)$ has even
denominator, as $\gcd(b, d) = 1$. The mediant $\hat\theta = r/t$, $t$ even, $r$ odd, corresponds to $G = 1 - 1/(2(\hat\theta + 1)) = (r
+ t/2)/(r + t)$, in lowest terms since $\gcd(2r + t, r + t) = \gcd(r, t) = 1$, with $h = r + t$ odd; conversely $k/h$ gives $r = 2k -
h > 0$ and $t = 2(h - k) > 0$, coprime. The e-denominators of the ends are $a + b$ and $c + d$, which sum to $h$, and $2G$ is the
mediant of the ends in $e$. If $e = 2k/h$, its left parent $a/q$ has $2kq - ah = 1$, so $q \equiv (2k)^{-1} \pmod h$; replacing $k$ by $h - k$
replaces $q$ by $h - q$, and exactly one of $k$, $h - k$ lies in $(\frac h2, h)$. So, by \eqref{tree:area}, the cells have total area
$\frac14(\mathcal S - \mathcal S_{\rm odd})$, where $\mathcal S$ and $\mathcal S_{\rm odd}$ are the sums of $1/(mn(m + n))$ over the ordered coprime pairs $(m, n)$ and over those with $m$
and $n$ odd. As $\sum_{m, n \ge 1} 1/(mn(m + n)) = 2\zeta(3)$ and the summand is homogeneous of degree $-3$, $\mathcal S = 2$; and as $1/(m + n) =
\int_0^1 x^{m + n - 1}\,dx$, $\sum_{m, n \text{ odd}} 1/(mn(m + n)) = \int_0^1 \operatorname{artanh}^2 x\,dx/x = \frac78\zeta(3)$, while
the greatest common divisor of two odd numbers is odd, so $\mathcal S_{\rm odd} = 1$.

(iii) By (ii) and \eqref{tree:area}, the cells with $h > Q$ have total area
\[ U(Q) := \sum_{\substack{h > Q \\ h \text{ odd}}} \frac1{2h^2} \sum_{\substack{q < h/2 \\ (q, h) = 1}} \Bigl(\frac1q + \frac1{h -
q}\Bigr) = \frac12 \sum_{\substack{h > Q \\ h \text{ odd}}} \frac{H^*(h)}{h^2}, \]
where $H^*(h)$ is the sum of $1/q$ over $0 < q < h$ prime to $h$.
By M\"obius inversion $H^*(h) = \sum_{d \mid h} \frac{\mu(d)}d(\log\frac hd + O(1)) = \frac{\varphi(h)}h\log h + E(h)$ with $|E(h)| \le
\sum_{d \mid h} (\log d + C)/d$, which is bounded on average, and $\sum_{h \le x,\ h \text{ odd}} \varphi(h)/h = \frac4{\pi^2}x +
O(\log x)$; by partial summation $U(Q) = \frac2{\pi^2}\log Q/Q + O(1/Q)$. As closing hits are even, the cells with $\ell > \Lambda$ for odd $\Lambda$ are those with $\ell > \Lambda - 1$, so let $\Lambda$ be even. By (i), a cell with $\ell > \Lambda$ has $h > \Lambda/2$, and a cell with
$\max(h_0, h_1) > \Lambda/2$ has $\ell > \Lambda$. So the area in (iii) lies between $U(\Lambda/2) - D$ and $U(\Lambda/2)$, where $D$, the area of the cells
with $h_0, h_1 \le \Lambda/2 < h$, is at most $\sum_{\Lambda/2 < h \le \Lambda} \frac1{2h^2}\sum_{h - \Lambda/2 \le q \le \Lambda/2} \frac1q \le \frac2{\Lambda^2}\sum_{1
\le j \le \Lambda/2} (\log\frac \Lambda{2j} + 1) = O(1/\Lambda)$; and $U(\Lambda/2) = \frac4{\pi^2}\log \Lambda/\Lambda + O(1/\Lambda)$.
\end{proof}
% s1164 referee C13 (user, option 1): the uniform launch on Z in the walk's coordinates (Jacobian by hand: at fixed G, dv = X ds;
% dX = 2X^2 dG; so dG ds = dX dv/(2X^3), total 1/4).
In the walk's coordinates (Lemma~\ref{tree:zone}), a launch uniformly distributed on $Z$ is a start $v$ uniformly distributed on
$(0, 1)$ and, independently, $X$ with density $2/X^3$ on $(1, \infty)$, since $dG\,ds = dX\,dv/(2X^3)$. So (iii) is the tail
$\Pr(p_X(u_0) > \Lambda/2)$, $u_0 = 1 - v/2$, of the walk under this law, and Proposition~\ref{tree:const} gives its constant term.

% s1163 (user: write up, audit, print): the constant term of the tail, replacing the measured "near 0.29/Lambda".
% general_triangles.md §s1162c (5)-(9); keeper probes/s1163_ztail_constant.py; audit audits/s1163_audit_ztail_constant.md.
The constant term of the tail needs more than $h$: it depends on where $\ell$ falls in the window (i). The position is governed
by a defect that obeys a recursion of its own, and its average is an integral for the even continued fraction map.

For $0 < z < 1$ with $1/z$ not an odd integer let $n(z)$ be the even integer with $|1/z - n(z)| < 1$, put $V(z) := |1/z - n(z)|$,
and call $z$ a \emph{minus point} if $1/z < n(z)$; this is the even continued fraction map \cite{KL96}. Let $z_0 := z$, $z_{i+1}
:= V(z_i)$ (stopping when $z_i = 0$), $\Pi_i := z_1 \cdots z_i$ ($\Pi_0 := 1$) and
\[ \Upsilon(z) := \sum_{i \ge 0:\ z_i \text{ a minus point}} (\Pi_i - \Pi_{i+1}) \in [0, 1], \]
the share of the decay of $\Pi_i$ made at minus points. This is defined off the countable set of $z$ whose orbit meets an odd $1/z_i$.

% CLAIMS: [TG-WINDOW-DEFECT]
\begin{lemma}[The window defect]\label{tree:defect}
For a cell $W(B)$ inside $Z$ let $a := h_0$, $b := h_1$ \eqref{tree:area} and $\delta := a + b - \frac12\ell(W(B))$, so that $1 \le
\delta \le a$ by Proposition~\ref{tree:tail}(i) and its proof.
\begin{enumerate}
\item $B$ has $(a, b, \delta) = (1, 2, 1)$. If $W(B)$ has $(a, b, \delta)$, then $WR(B)$, $WT(B)$ and $WS(B)$ have $(a, b + 2a, \delta)$,
$(b, 2b + a, \delta)$ and $(b, 2b - a, \delta + b - a)$.
\item $a < b$, and $W \mapsto (a, b)$ is a bijection from the words onto the pairs of coprime integers $0 < a < b$ with $a + b$
odd.
\item $\delta = 1 + a\,\Upsilon(a/b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We use the proof of Proposition~\ref{tree:tail}(i): the ends $W(0)$, $W(1)$ of the edge $W((0, 1))$ have vectors $(n_i, m_i)$ in
lowest terms, $h_0, h_1$ are their sums $n_i + m_i$, and a letter $L$ written on the left acts on an end vector by the integer
matrix $M_L$ of \eqref{tree:mats}, so $W$ acts by $M_W := M_{L_1} \cdots M_{L_k}$, $W = L_1 \cdots L_k$ (the entries are
non-negative and the determinants $\pm1$, so images of primitive vectors are primitive). Put $\vec\delta(W) := (\delta_p, \delta_u)$, the order of the proof of Proposition~\ref{tree:tail}(i) reversed so that the
matrices act on $\vec\delta$ as on the ends $(n, m)$. The
formulas there say $\vec\delta(LW) = M_L\,\vec\delta(W) - [L = T](1, 0)$, and $\vec\delta$ of the empty word is $(0, 1)$; so
\begin{gather*} \vec\delta(W) = M_W(0, 1) - \sum_{i:\ L_i = T} M_{L_1 \cdots L_{i-1}}(1, 0), \\ \vec\delta(WL) = \vec\delta(W) + M_W\bigl(\vec\delta(L) - (0, 1)\bigr), \end{gather*}
with $\vec\delta(S) = (1, 1)$, $\vec\delta(R) = (0, 1)$ and $\vec\delta(T) = (1, 1) - (1, 0) = (0, 1)$. As $\delta$ is the sum of the entries of $\vec\delta$, $\delta(WR) =
\delta(WT) = \delta(W)$ and $\delta(WS) = \delta(W) + |M_W(1, 0)|$, where $|(n, m)| := n + m$. The edge of $WL$ is $W(L((0, 1)))$, and
$L((0, 1))$ is $(1, 2)$, $(0, \frac13)$, $(1, \frac23)$ for $L = S, R, T$, with end vectors $(1, 1)$, $2(1, 1) - (0, 1)$; $(0, 1)$, $(1,
1) + 2(0, 1)$; $(1, 1)$, $2(1, 1) + (0, 1)$. Applying $M_W$ and $|\cdot|$, with $|M_W(0, 1)| = a$ and $|M_W(1, 1)| = b$, gives the three
pairs (this is the order of \eqref{tree:area}: the change of variable $e = (2\hat\theta + 1)/(\hat\theta + 1)$, of matrix
$\varphi = \begin{psmallmatrix} 2 & 1 \\ 1 & 1 \end{psmallmatrix}$, conjugates the matrices \eqref{tree:mats} to those of
Proposition~\ref{tree:areas}, and as $\varphi$ has bottom row $(1, 1)$ and $\varphi^{-1}(1, 1) = (0, 1)$, $\varphi^{-1}(3, 2) = (1, 1)$,
the bottom row $(c, d)$ there has $c + d = |M_W(0, 1)|$ and $3c + 2d = |M_W(1, 1)|$), and $|M_W(1, 0)| = b - a$. For $B$, the ends are $\frac01$, $\frac11$ and $\vec\delta = (0, 1)$.

(ii) $a < b$ holds for $B$ and is kept by the three maps of (i). By Proposition~\ref{tree:tail}(ii) the cells with $h = a + b$ have
the pairs $\{q, h - q\}$, $\gcd(q, h) = 1$, each once; ordering each pair gives the bijection, and $\gcd(a, b) = \gcd(a, h) = 1$.

(iii) By (i), the last letter of $W$ is read off $(a, b)$ (Figure~\ref{fig:defect}): it is $S$ if $a < b < 2a$, $T$ if $2a < b < 3a$ and $R$ if $b > 3a$, and
removing it gives $(2a - b, a, \delta - (b - a))$, $(b - 2a, a, \delta)$, $(a, b - 2a, \delta)$; the sum $a + b$ stays odd, so no
$1/z_i$ below is an odd integer and $\Upsilon(a/b)$ is defined. Let $z :=
a/b$ and $n := n(z)$. Removing the $\frac12(n - 2)$ letters $R$ at the end and then one $T$ or $S$ carries $(a, b)$ to $(|b - na|,
a) = (a z_1, a)$, with $z_1 = V(z)$; the letter is $S$ exactly when $z$ is a minus point, and then $\delta$ drops by $b - (n -
1)a = a(1 - z_1) = a(\Pi_0 - \Pi_1)$. Repeating, the pair after $j$ such stages is $(a\Pi_j, a\Pi_{j-1})$, and the defect drops by
$a(\Pi_i - \Pi_{i+1})$ at each stage $i$ at which $z_i$ is a minus point. The first entry decreases, so the descent ends, at $B$, where $\delta = 1$. It ends at a stage with $1/z_j = n_j$ an even
integer, so that the pair is $(1, n_j)$: removing the $\frac12(n_j - 2)$ letters $R$ reaches $B$ and leaves $\delta$ unchanged, and $z_j$
is not a minus point and $V(z_j) = 0$, so no later term of $\Upsilon$ contributes.
\end{proof}

% s1164 referee C19 (user, option 1): the descent of Lemma tree:defect(iii). Keeper probes/s1164_tgIV_defect_fig.py (controls:
% append = prepend rules, region rule recovers W, delta = 1 + a Upsilon(a/b), on all 3280 words of length <= 7; S/T swapped fires 3272).
\begin{figure}[tbp]
\centering
\includegraphics[width=0.55\textwidth]{fig_defect.pdf}
\caption{The descent of Lemma~\ref{tree:defect}(iii) for the cell $SSTR(B)$, with $(a, b, \delta) = (4, 19, 3)$. The lines $b = 2a$ and
$b = 3a$ split the cone $0 < a < b$ into the regions where the last letter of $W$ is $S$, $T$, $R$; removing it maps $(a, b)$ to
$(2a - b, a)$, $(b - 2a, a)$, $(a, b - 2a)$, and $\delta$ drops by $b - a$ exactly at the letters $S$ (red), here $3 \to 2 \to 1$, ending
at $B = (1, 2)$ with $\delta = 1$. Grouped as in the proof (the letters $R$, then one $T$ or $S$), the steps are those of the even
continued fraction map on $z = a/b$, and the letters $S$ are its minus points.}
\label{fig:defect}
\end{figure}

% CLAIMS: [ECF-UPSILON]
\begin{lemma}[An even continued fraction integral]\label{tree:ecf}
$\displaystyle \int_0^1 \Upsilon(z)\,\frac{dz}{1 + z} = \frac12$.
\end{lemma}

\begin{proof}
The inverse branches of $V$ are $\varphi_{n, \pm}(t) := 1/(n \pm t)$, $n \ge 2$ even, $t \in (0, 1)$, the minus points being the
images of the $\varphi_{n, -}$. Let $\mathcal L_\pm f(t) := \sum_n f(\varphi_{n, \pm}(t))\,|\varphi'_{n, \pm}(t)|$ and $\mathcal L := \mathcal L_+ + \mathcal L_-$, so
that $\int_0^1 u(V(z)) f(z)\,dz = \int_0^1 u\,\mathcal Lf$ for measurable $u, f \ge 0$. For $H(t) := 1/(1 - t^2)$,
\[ \mathcal L_\pm H(t) = \sum_{\substack{n \ge 2 \\ n \text{ even}}} \frac1{(n \pm t)^2 - 1} = \frac12\sum_{\substack{n \ge 2 \\ n \text{ even}}}
\Bigl(\frac1{n - 1 \pm t} - \frac1{n + 1 \pm t}\Bigr) = \frac1{2(1 \pm t)}, \]
so $\mathcal LH = H$ (the classical invariant density of $V$; the rung map $\mathcal E$ of Lemma~\ref{tree:rungmap}, a different
map, has the same one, Remark~\ref{tree:lawsrem}). Put $Kf(t) := t\,\mathcal Lf(t)$ and $w(t) := 1/(1 + t)$; then $H - KH = (1 - t)H = w$.

As $\Pi_{i+1} = \Pi_i V(z_i)$, $\Upsilon = \sum_{i \ge 0} \Pi_i\, g(z_i)$ with $g(t) := [t \text{ a minus point}](1 - V(t)) \ge 0$. By
induction on $i$, $\int_0^1 \Pi_i\,u(z_i) f = \int_0^1 u\,K^if$ for $u, f \ge 0$ (write $\Pi_i u(z_i) = V \cdot (\Pi_{i-1}u(z_{i-1}))
\circ V$). So, by monotone convergence, $\int_0^1 \Upsilon w = \int_0^1 g\,\mathcal G$ with $\mathcal G := \sum_{i \ge 0} K^iw$.

Iterating $H = w + KH$ gives $H = \sum_{i < N} K^iw + K^NH$, so $\mathcal G \le H$ and $\nu := H - \mathcal G = \lim_N K^NH \ge 0$, a decreasing limit
dominated by $H$, satisfies $\nu = K\nu$. Then $\int_0^1 \nu(t)(1 - t)\,dt \le \int_0^1 H(t)(1 - t)\,dt = \log 2$ is finite and
\[ \int_0^1 \nu(t)(1 - t)\,dt = \int_0^1 (K\nu)(t)(1 - t)\,dt = \int_0^1 \nu(z)\,V(z)\bigl(1 - V(z)\bigr)\,dz. \]
But $V(1 - V) < 1 - z$ on $(0, 1)$: for $z < \frac12$ the left side is at most $\frac14$, and for $z \ge \frac12$, $V = 2 - 1/z$ and
$(1 - z) - V(1 - V) = (1 - z)^3/z^2$. Hence $\nu = 0$ almost everywhere, $\mathcal G = H$, and
\[ \int_0^1 \Upsilon w = \int_0^1 g H = \int_0^1 (1 - t)\,\mathcal L_-H(t)\,dt = \int_0^1 \frac{1 - t}{2(1 - t)}\,dt = \frac12, \]
substituting $z = \varphi_{n, -}(t)$ on each minus branch, where $V(z) = t$.
\end{proof}

% CLAIMS: [TG-ZTAIL-CONST]
\begin{proposition}[The constant term]\label{tree:const}
As $\Lambda \to \infty$, the cells inside $Z$ that close after hit $\Lambda$ have area
\[ \frac4{\pi^2}\,\frac{\log \Lambda}\Lambda + \frac{c_Z}\Lambda + o\Bigl(\frac1\Lambda\Bigr), \qquad c_Z := \frac4{\pi^2}\Bigl(\frac12 + \gamma
- \frac{\zeta'(2)}{\zeta(2)} - \frac43\log 2\Bigr) = 0.29301\ldots, \]
where $\gamma$ is Euler's constant. So $\Pr(\ell > \Lambda) = (16/\pi^2)\log \Lambda/\Lambda + 4c_Z/\Lambda + o(1/\Lambda)$ in
Proposition~\ref{tree:tail}(iii).
\end{proposition}

\begin{proof}
Odd $\Lambda$ may be replaced by $\Lambda - 1$, which changes the right side by $o(1/\Lambda)$; let $\Lambda$ be even and $Q :=
\Lambda/2$. As $\ell > \Lambda$ forces $h > Q$, the area is $U(Q) - D_Q$, with $U$ as in the proof of Proposition~\ref{tree:tail}(iii) and
$D_Q$ the area of the cells with $h > Q$ and $\ell \le \Lambda$. We show
\begin{gather*} \text{(a)}\ \ U(Q) = \frac2{\pi^2}\,\frac{\log Q}Q + \frac{c_U}Q + o\Bigl(\frac1Q\Bigr), \qquad \text{(b)}\ \ Q D_Q \to
\frac1{\pi^2}, \\ c_U := \frac2{\pi^2}\Bigl(1 + \gamma - \frac{\zeta'(2)}{\zeta(2)} - \frac13\log 2\Bigr). \end{gather*}
With $Q = \Lambda/2$ these give the area $\bigl(\frac4{\pi^2}\log \Lambda + 2c_U - \frac4{\pi^2}\log 2 - \frac2{\pi^2}\bigr)/\Lambda +
o(1/\Lambda)$, and $2c_U - \frac4{\pi^2}\log 2 - \frac2{\pi^2} = c_Z$.

(a) Let $\mathcal F(s) := \sum_{d \text{ odd}} \mu(d)d^{-s} = (\zeta(s)(1 - 2^{-s}))^{-1}$, so $\mathcal F(2) = 8/\pi^2$ and $\mathcal F'(2)/\mathcal F(2) =
-\zeta'(2)/\zeta(2) - \frac13\log 2$. Möbius inversion gives $H^*(h) = \sum_{d \mid h} \frac{\mu(d)}d\,\mathrm{H}_{h/d - 1}$, with
$\mathrm{H}_k$ the harmonic numbers, and $\mathrm H_{k - 1} = \log k + \gamma + O(1/k)$. For odd $h = dk$, $d$ and $k$ are odd; with
$\sum_{k \le y,\ k \text{ odd}} (\log k + \gamma) = \frac y2(\log y + \gamma - 1) + O(\log(y + 2))$,
\begin{align*} \mathcal H(x) := \sum_{\substack{h \le x \\ h \text{ odd}}} H^*(h) &= \frac x2\sum_{d \text{ odd}} \frac{\mu(d)}{d^2}\Bigl(\log\frac xd +
\gamma - 1\Bigr) + O(\log^2 x) \\ &= Ax\log x + Bx + O(\log^2 x), \end{align*}
with $A := \frac12\mathcal F(2) = 4/\pi^2$ and $B := \frac12\bigl((\gamma - 1)\mathcal F(2) + \mathcal F'(2)\bigr)$. By partial summation, $U(Q) = \frac12\bigl(-\mathcal H(Q)/Q^2
+ 2\int_Q^\infty \mathcal H(t)t^{-3}\,dt\bigr) = (A\log Q + 2A + B)/(2Q) + O(\log^2 Q/Q^2)$, and $A + \frac12B = c_U$.

(b) By Lemma~\ref{tree:defect}(ii), (iii), $\ell \le \Lambda$ means $a + b - Q \le \delta = 1 + a\Upsilon(a/b)$, so
\[ Q D_Q = \sum \frac Q{2ab(a + b)} = \frac1{2Q^2} \sum \varsigma\Bigl(\frac aQ, \frac bQ\Bigr), \qquad \varsigma(\alpha, \beta) :=
\frac1{\alpha\beta(\alpha + \beta)}, \]
over the coprime pairs $0 < a < b$ with $a + b$ odd and $Q < a + b \le Q + 1 + a\Upsilon(a/b)$. These pairs have density
$4/\pi^2$: for each of the residue classes $(1, 0)$, $(0, 1)$ modulo $2$, Möbius inversion over odd $d$ counts $\frac14\mathcal F(2)Q^2
\operatorname{area}(\Omega) + O(Q\log Q)$ coprime points in $Q\Omega$, for a box $\Omega$. For $c \ge 0$ let $\Omega_c := \{(\alpha,
\beta) : 0 < \alpha < \beta,\ 1 < \alpha + \beta \le 1 + c + \alpha\Upsilon(\alpha/\beta)\}$. The points counted lie in $Q\Omega_{1/Q}$ and
contain those in $Q\Omega_0$. As $\Upsilon$ is bounded and continuous off a countable set (below), each $\Omega_c \cap \{\alpha >
\eta\}$, $\eta > 0$, is Jordan measurable, and $\varsigma$ is continuous and bounded on it; so the Riemann sums converge, and the $\liminf$ and $\limsup$ of $\frac1{2Q^2}\sum$
over those points with $a > \eta Q$ lie between $\frac2{\pi^2}\int_{\Omega_0 \cap \{\alpha > \eta\}} \varsigma$ and $\frac2{\pi^2}\int_{\Omega_c
\cap \{\alpha > \eta\}} \varsigma$ for every $c > 0$; the latter tends to the former as $c \to 0$, so the limit exists. The points with $a \le \eta Q$ have $b > Q - a
\ge (1 - \eta)Q$ and, as $\delta \le a$, $b \le Q$: at most $a$ of them for each $a$, and contribute at most $\sum_{a \le \eta Q} \frac{aQ}{2a(1 - \eta)Q^2} \le
\eta/(2(1 - \eta))$; the same bound holds for the integral. So $Q D_Q \to \frac2{\pi^2}\int_{\Omega_0} \varsigma$. In $t := \alpha/\beta \in (0, 1)$,
$s := \alpha + \beta$ one has $d\alpha\,d\beta = s(1 + t)^{-2}\,ds\,dt$ and $\varsigma = (1 + t)^2/(s^3t)$, and $\Omega_0 = \{1 < s \le 1/(1 -
t\Upsilon(t)/(1 + t))\}$, so
\[ \int_{\Omega_0} \varsigma = \int_0^1 \frac{dt}t\int_1^{1/(1 - t\Upsilon(t)/(1 + t))} \frac{ds}{s^2} = \int_0^1 \frac{\Upsilon(t)}{1 + t}\,dt =
\frac12 \]
by Lemma~\ref{tree:ecf}, and $Q D_Q \to 1/\pi^2$.

Continuity: let $z$ be irrational. On a neighbourhood of $z$ the first $N$ steps of the orbit use the same branches, so the first $N$
terms of $\Upsilon$ are continuous at $z$, and the rest is at most $\Pi_N$, which is continuous at $z$. And $\Pi_N(z) \to 0$: in the
proof of Lemma~\ref{tree:defect}(iii) the stages act on real pairs $(a_j, b_j) = (\Pi_j, \Pi_{j-1})$ by $a_{j+1} = |b_j - n_ja_j| <
a_j$, $b_{j+1} = a_j$; if $a_j \downarrow a_* > 0$, then $n_j = 2$ for large $j$ (else $a_{j+1} \ge 4a_j - a_{j-1} \to 3a_*$), and as $a_{j-1}/a_j \to 1$,
eventually $a_{j-1} < 2a_j$, so $a_{j+1} = 2a_j - a_{j-1}$ and $a_{j+1} - a_j = a_j - a_{j-1}$ is a constant, which must be $0$,
contradicting $a_{j+1} < a_j$.
\end{proof}
Lemma~\ref{tree:defect}(i) adds the innermost letter, so it reads a word from the outermost letter inwards, the opposite order to
Theorem~\ref{thm:tree}(iii); the defect depends on the whole word, not only on its first or last letters.
% s1164 (user): the measured "4.5e7 cells, ell <= 32 000, constant near 0.29" (s1074_panel_tail) dropped -- Prop 2.14 proves it.
% general_triangles.md §s1074 (1); audit audits/s1074_audit_cell_area.md (0 F; G5 projectivity, G17 lowest terms, both in this text).
% Unnumbered (s1074: to keep the section's numbers; s1160 the user freed the numbering, but nothing cites this paragraph).

\section{Cells on a fibre}\label{sec:fibre}

On one fibre the tree is read by a descent. In $\hat\theta = X - 1$ the maps $S$, $R$, $T$ carry $(0, \infty)$ onto the disjoint
intervals $(1, \infty)$, $(0, \frac12)$, $(\frac12, 1)$ \eqref{tree:mats}. The \emph{descent} of $\hat\theta \in (0, \infty)$ is
$\hat\theta_0 := \hat\theta$ and, while $\hat\theta_k \notin \{\frac12, 1\}$, $\hat\theta_{k+1} := L_{k+1}^{-1}(\hat\theta_k)$, where $L_{k+1}$ is $S$, $R$
or $T$ as $\hat\theta_k$ lies in $(1, \infty)$, $(0, \frac12)$ or $(\frac12, 1)$; its \emph{letters} are $L_1, L_2, \dots$, and off the
countable set of points whose descent stops it is infinite.

% s1158 referee R14 (user, option 1): the argument was in Cor 2.10 (a), the proof of Prop 2.12(ii) and Cor 2.15 (statement and proof);
% now stated once here (from Cor 2.15's proof, audited s1143: audits/s1143_audit_window_itin.md) and cited by name.
\begin{lemma}[The descent]\label{tree:descent}
% CLAIMS: none
\begin{enumerate}
\item A cell is an open convex polygon, so the values on it of a monotone function $\phi(G)$ form an open interval $I$, the
interval of $\phi$ it \emph{sweeps}; its section at $G$ is non-empty if and only if $\phi(G) \in I$.
\item Let $W$ be a word and $\Delta \subset (0, 1)$ an open interval. Then $\hat\theta \in W(\Delta)$ if and only if $W$ is a prefix $L_1 \cdots
L_n$ of the letters of the descent of $\hat\theta$ and $\hat\theta_n \in \Delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The image of an open convex set under the projection $(G, s) \mapsto G$ is an open interval, and $\phi$ is monotone.
(ii) If $W = LW'$, then $W(\Delta) \subset L((0, \infty))$, which fixes $L = L_1$ and excludes $\hat\theta \in \{\frac12, 1\}$, and $\hat\theta_1 =
L^{-1}(\hat\theta) \in W'(\Delta)$; by induction on $|W|$, $\hat\theta \in W(\Delta)$ makes $W$ a prefix with $\hat\theta_{|W|} \in \Delta$. Conversely
$\hat\theta = W(\hat\theta_{|W|})$.
\end{proof}

\begin{corollary}\label{cor:fibrecount}
% CLAIMS: [TG-FIBRE-COUNT]
Let $\frac12 < G < 1$ and $\theta := \{X\} = [0; a_1, \dots, a_n]$, $n = \infty$ if $\theta$ is irrational, with convergents
$p_k/q_k$, $p_{-1}/q_{-1} = 1/0$, $p_0/q_0 = 0/1$.
\begin{enumerate}
\item The cells inside $Z$ whose section at $G$ is a non-empty open interval number
\begin{align*} N(G) &= \#\{\text{odd--odd Farey edges whose open interval contains } \theta\} \\ &= \sum_{0 \le k < n} [q_k
\text{ odd}] \cdot \begin{cases} \lceil a_{k+1}/2 \rceil & \text{if } q_{k-1} \text{ is odd}, \\ \lfloor a_{k+1}/2 \rfloor &
\text{if } q_{k-1} \text{ is even}, \end{cases} \end{align*}
and $N(G) = 0$ at $\theta = 0$.
\item $N(G) = \infty$ if and only if $G$ is irrational.
\item At $G = p/q$ in lowest terms, infinitely many cells inside $Z$ have $G$ as an end of their range of $G$ if $q$ is even, and
none does if $q$ is odd.
\end{enumerate}
\end{corollary}
% [TG-FIBRE-COUNT]: PROVED (hand, §s1060 (6)) + AUDITED (audits/s1059_audit_tg_fibre_count.md; proof audit
% audits/s1060_audit_tg_fibre_count_proof.md: 0 F, 0 G, 2 W repaired). Checked: 88/88 rational G, q <= 25 (probes/s1058_z_count.py);
% audit 215/215, q <= 37; formula = brute-force edge count 1102/1102.

\begin{proof}
(a) \emph{Reduction to edges.} By Theorem~\ref{thm:tree}(i), (ii) the cells inside $Z$ are the $W(B)$, and $W(B)$ sweeps the
odd--odd edge $W((0, 1))$ in the variable $X - 1$, each map being fibred over $X - 1$; by Lemma~\ref{tree:descent}(i) its section at $X$
is non-empty if and only if $X - 1$ lies in the open edge. So $N(G)$ is the number of odd--odd edges
containing $X - 1$. No Farey edge with finite end points contains an integer in its interior, and $S$ preserves the odd--odd edges;
so this is the number of odd--odd edges in $(0, 1)$ containing $\theta$, and it is $0$ at $\theta = 0$.

(b) \emph{The count.} The Farey edges whose interior contains $\theta \in (0, 1)$ are the Stern--Brocot intervals on the path to
$\theta$; grouped by runs they are the intervals between $(p_{k-1} + ip_k)/(q_{k-1} + iq_k)$ and $p_k/q_k$, $0 \le i < a_{k+1}$, $0
\le k < n$, each counted once (the interval $i = a_{k+1}$ of run $k$ is the interval $i = 0$ of run $k + 1$). Such an edge is
odd--odd if and only if $q_k$ and $q_{k-1} + iq_k$ are odd. If $q_k$ is even there is none. If $q_k$ is odd the parity of
$q_{k-1} + iq_k$ alternates in $i$, starting from that of $q_{k-1}$, which gives $\lceil a_{k+1}/2 \rceil$ odd values if $q_{k-1}$
is odd and $\lfloor a_{k+1}/2 \rfloor$ if it is even.

(c) \emph{Infinitude.} At rational $\theta$ the sum is finite. At irrational $\theta$ suppose it finite. Then for all large $k$,
$q_k$ odd forces $q_{k-1}$ even and $a_{k+1} = 1$. Consecutive denominators are coprime, so $(q_{k-1}, q_k) \bmod 2 \in \{(1, 1),
(1, 0), (0, 1)\}$; from $(1, 0)$ the next pair is $(0, 1)$, and from $(0, 1)$ with $a_{k+1} = 1$ it is $(1, 1)$, which contributes
$\lceil a_{k+2}/2 \rceil \ge 1$. So contributions recur, a contradiction. And $\theta$ is irrational if and only if $G$ is.

(d) \emph{Ends.} By (a), a cell has $G$ as an end of its range if and only if $\theta$ is an end point of its edge. Write $\theta =
c/D$ in lowest terms ($D = 1$ at $\theta = 0$), and let $c'/D'$ be one Farey neighbour of it; its Farey neighbours are the
fractions $(c' + jc)/(D' + jD)$, $j \in \Z$, $D' + jD \ne 0$, normalized to a positive denominator $|D' + jD|$ of the same parity.
An odd--odd edge ending at $\theta$ needs $D$ odd, and then $D' + jD$ is odd for every other $j$: infinitely many edges, all in
$(0, \infty)$ after the translation of (a). If $D$ is even there is none. Finally $\theta = \{q/(2(q - p))\}$ with $\gcd(q, q - p)
= 1$: for odd $q$ the reduced denominator $2(q - p)$ is even, and for even $q$ ($p$ odd) it is $q - p$, which is odd. So $D$ is odd
if and only if $q$ is even.
\end{proof}
% Ledger: §s1060 (6) (a)-(d), audit repairs folded in (open edges, s1059 audit W; integer interiors, audit a4; sign normalization,
% audit d2).

\begin{remark}\label{tree:pile}
% CLAIMS: [TG-FIBRE-COUNT](n)
Part (iii) is about cells \emph{ending} on the fibre, not about cells accumulating at it: at both parities cells can pile up at
isolated points of a fibre. At $G = \frac57$ ($\theta = \frac34$, even denominator, so no cell ends on the fibre) the cells
$TTS^k(B)$ shrink to the point $(X, v) = (\frac74, \frac12)$ on it, a vertex of $T(B)$ on an edge of $B$: $S^k(B)$ runs off to $X =
\infty$, $T$ carries $X = \infty$ to $(X, v) = (\frac32, 0)$, and $T$ carries that point to $(\frac74, \frac12)$.
\end{remark}
% Ledger: §s1058 (5) picture reading, CORRECTED by the s1059 audit (row 5c: "accumulate iff q even" was FALSE); the limit point is
% exact (images of points under T), written out by the drafter from the ledger's example; the ledger's fold times
% (45, 87, 157, 437) are launch-level figures and are omitted.

% s1161 referee B20: Remark 'Below 1/2' folded into Remark tree:itinclass (Comparison with [TGIII]).
% Economy call S10 (audits/s1059_tg2_theorem_economy.md): (A), with this comparison. T_G I eq:rule = (1.1) in its compile.

% s1156 (user s1155: [WINDOW-ITIN] printed here; tex/tgt §7 cites it). Placed after every Section-2 item cited by number
% elsewhere (tgt cites Theorem 2.6; T_G V cites Section 4 only), so no external citation shifts.
On a single fibre below $\frac12$, Theorem~\ref{thm:tree}(iv) becomes a descent, as the tree does above (Lemma~\ref{tree:descent}).

\begin{corollary}[The cells on a fibre below $\frac12$]\label{cor:windowitin}
% CLAIMS: [WINDOW-ITIN]
% s1164 referee C15 (user, option 1): the class-point clause of [WINDOW-ITIN], proved since s1156 inside Remark tree:itinclass,
% promoted to part (ii) here; its proof is that remark's derivation, unchanged.
\begin{enumerate}
\item[(i)] Let $\frac14 < G < \frac12$ and $\theta := 1/(2G) - 1 \in (0, 1)$, with descent $\theta_0, \theta_1, \dots$ and letters $L_1, L_2,
\dots$ (Lemma~\ref{tree:descent}). A staying cell $P$ inside $\frac14 < G < \frac12$ has a non-empty section at
$G$ if and only if, for a prefix $W = L_1 \cdots L_n$, $n \ge 0$, of the descent,
\begin{enumerate}
\item[(a)] $J(P) = W(B)$, where $\theta_n \in (0, 1)$, $W$ contains $S$, and the part of $W$ before its first $S$ has an odd number of
$T$'s; or
\item[(b)] $J(P) = W(F)$, where $W \in \{R, T\}^*$ has an even number of $T$'s and $\theta_n \in (0, \frac12)$; or
\item[(c)] $J(P) = W(F^*)$, where $W \in \{R, T\}^*$ has an odd number of $T$'s and $\theta_n \in (\frac12, 1)$.
\end{enumerate}
Distinct prefixes give distinct cells.
\item[(ii)] Let $G^* = 1/(2\xi)$ with $\xi = [1; a_1, \dots, a_n]$, $n$ odd, $a_1$ odd and $a_2, \dots, a_n$ even, in the expansion
whose last digit is at least $2$ (the class \cite[(1.1)]{TGIII} at the scale $K = -1$). Then the descent of $\theta = [0; a_1, \dots,
a_n]$ is $w := R^{(a_1 - 1)/2}\prod_{i = 2}^n TR^{a_i/2 - 1}$, ending at $\theta_{|w|} = 1$, and the staying cells meeting the fibre of
$G^*$ are $L_1$ and the $J^{-1}(p(F))$ or $J^{-1}(p(F^*))$, as $p$ has an even or an odd number of $T$'s, for the proper prefixes $p$
of $w$ such that $p$ followed by its next letter has an even number of $T$'s: $\frac12(1 + a_1 + a_3 + \dots + a_n)$ cells in all.
\end{enumerate}
\end{corollary}
% general_triangles.md §s1143 (3); audit audits/s1143_audit_window_itin.md (31 rows, 0 F; GAP = "every other staying launch lies
% in some J^{-1}F(P)" -> the Pointwise/Cells steps of the proof of (iv) above; WRONG-SCOPE = cor:fibrecount (a) cited for its
% argument, which needs only an open convex polygon fibred over theta -- as written here). Keeper probes/s1143_window_itin.py.

\begin{proof}
(i) By Theorem~\ref{thm:tree}(iv), $J(P)$ is $W(B)$, $W(F)$ or $W(F^*)$ for exactly one $W$ of the form (a), (b) or (c), and $P$ sweeps
the interval $W(I)$ of $\theta$, with $I = (0, 1)$, $(0, \frac12)$, $(\frac12, 1)$ respectively. By Lemma~\ref{tree:descent} its section at
$G$ is non-empty if and only if $\theta \in W(I)$, that is, as $I \subset (0, 1)$, if and only if $W$ is a prefix of the descent with
$\theta_{|W|} \in I$. Distinct prefixes give distinct cells: $F$ and $F^*$ are disjoint parts of $B$, so $J(P) \subset W(B)$, the $W(B)$ are disjoint
(Theorem~\ref{thm:tree}(i)), and a word of type (a) contains $S$ while those of types (b), (c) do not.

(ii) In $y := 1/\theta$ the step $R^{-1}$ is $y \mapsto y - 2$ on $y > 2$, and $T^{-1}$ sends $y = 1 + 1/z$, $z > 1$,
to $z - 1$; so $(a_1 - 1)/2$ steps $R$ take $y = [a_1; a_2, \dots]$ to $[1; a_2, \dots]$, a step $T$ takes this to $[a_2 - 1; a_3,
\dots]$, then $a_2/2 - 1$ steps $R$ to $[1; a_3, \dots]$, and the last block ends at $y = 1$. As $w$ has no $S$, case (a) of (i) is empty;
since $\theta_k < \frac12$ exactly when the next letter is $R$, cases (b) and (c) give the cells $J^{-1}(p(F))$, $J^{-1}(p(F^*))$ of
the statement. There are $\frac12(a_1 - 1) + \frac12(a_3 + a_5 + \dots + a_n)$ of them; the only other staying cell meeting the fibre is
$L_1$ (Theorem~2(ii)), whose launches fold at once (proof of Theorem~\ref{thm:tree}(iv)).
\end{proof}

\begin{remark}[Comparison with \cite{TGIII}]\label{tree:itinclass}\label{tree:below}
% CLAIMS: [CLASS-COUNT](c)
The counterpart of Corollary~\ref{cor:fibrecount} below $\frac12$ is the cell count at the finite points of \cite[Thm.~1(iii),
Cor.~3.7]{TGIII}: at a point $\xi^* = [c_K; a_1, \dots, a_n]$ of the class \cite[(1.1)]{TGIII} the whole leg has $K + \frac12(3 + a_1
+ a_3 + \dots + a_n)$ cells. That count is of \emph{all} leg cells, at the \emph{finite points} of one class of one scale; Corollary~\ref{cor:fibrecount}
counts the cells of the staying zone at \emph{every} $G \in (\frac12, 1)$, where there are no finite points \cite[Thm.~1]{TGI} and
the count is infinite at irrational $G$. At $K = -1$ the two counts meet: by Corollary~\ref{cor:windowitin}(ii) the staying cells at a class point number $\frac12(1 + a_1 +
a_3 + \dots + a_n)$, the number of all cells of the leg there \cite[Thm.~1(iii)]{TGIII}, so every cell there stays, recovering
\cite[Thm.~1(i)]{TGIII} at $K = -1$.
% s1164 referee C15: the K = -1 derivation moved into the proof of Corollary cor:windowitin(ii).
\end{remark}

\section{Counting laws}\label{sec:laws}

Corollary~\ref{cor:fibrecount}(ii) makes the count infinite at almost every $G$. It becomes finite if the cells are truncated by
width or by depth, and each truncation then grows at a deterministic rate, in measure in $G$.

\begin{lemma}[The rung map]\label{tree:rungmap}
Let $\theta \in (0, 1)$ be irrational. For $0 < \vartheta < \frac12$ put $m(\vartheta) := \lfloor 1/(2\vartheta) \rfloor$, $r := 1/\vartheta - 2m(\vartheta)$ and
$\mathcal E(\vartheta) := \|1/r\| \in (0, \frac12)$, the distance from $1/r$ to the nearest integer. Let $\theta_0 := \theta$ if $\theta < \frac12$
and $\theta_0 := 1 - \theta$ otherwise, $\theta_{k+1} := \mathcal E(\theta_k)$, $m_k := m(\theta_k)$, $\varpi_0 := 1$ and $\varpi_{k+1} :=
\varpi_k(1 - 2m_k\theta_k)$.
\begin{enumerate}
\item Every cell of $A(\theta)$ is, for exactly one $k$, one of $m_k$ cells of $v$-length $2\theta_k\varpi_k$, the \emph{rungs} of the
\emph{step} $k$ (the chain of rungs is drawn in \cite[Figs.~1--2]{AK26}, one step of it in Figure~\ref{fig:tree}(c)); so
\begin{equation}\label{tree:rungsum}
N_A(\varepsilon) = \sum_{k \ge 0} m_k \cdot [2\theta_k \varpi_k > \varepsilon],
\end{equation}
where $N_A(\varepsilon)$ is the number of cells of $A(\theta)$ longer than $\varepsilon$ in $v$.
\item $\mathcal E$ is a Gibbs--Markov map of $\mathcal I := (0, \frac12)$ with full branches, preserving the probability $\varrho :=
\omega\,d\theta/(\frac12\log 3)$, $\omega(\theta) := 1/(1 - \theta^2)$, and $\varrho(m \ge M) \sim 1/(M\log 3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $0 < \theta < \frac12$, $m := \lfloor 1/(2\theta) \rfloor \ge 1$ and $r := 1/\theta - 2m \in (0, 2)$. Apply
(R2) of \cite[Lemma~2.1]{AK26} $m$ times: the $j$-th application ($0 \le j < m$) is at $\theta/(1 - 2j\theta)$ on a window of length
$1 - 2j\theta$, so its rung has $v$-length $2\theta$; afterwards the window has length $1 - 2m\theta = r\theta$ and the rotation number
is $1/r$. Reduce by (P) and, if the result exceeds $\frac12$, flip by (D); both are isometries of the window. The new rotation number is $\mathcal E(\theta)$. A cell of return time $\tau$ that is not the rung is carried by (R2) to a cell of
return time less than $\tau$ (in the proof of \cite[Lemma~2.1]{AK26} the walk returns one step after the collapsed walk, which counts only
some of its steps), and (P), (D) keep $\tau$; so every cell of $A(\theta)$ is a rung at exactly one application of (R2). With $\theta_k$, $m_k$, $\varpi_k$ as in the statement, the $\varpi_k$ being the window lengths, this is (i).

(ii) Write $\mathcal I := (0, \frac12)$. On each interval of $\theta$ on which $m$ is constant and $1/r$ lies in one
interval $(j - \frac12, j)$ or $(j, j + \frac12)$, $j \ge 1$, the map $\mathcal E$ is a M\"obius map onto $\mathcal I$; its inverse
branches are
\[ \zeta_{m, j, \pm}(\upsilon) = \frac1{2m + r}, \qquad r = \frac1{j \pm \upsilon}, \qquad m, j \ge 1, \]
that is, $\zeta_{m, j, \pm}(\upsilon) = (j \pm \upsilon)/(2m(j \pm \upsilon) + 1)$, with poles at $\upsilon = \mp(j + 1/(2m))$, at
distance at least $\frac12$ from $\overline{\mathcal I}$. Hence $|\zeta''/\zeta'| = 2/|\upsilon - \text{pole}| \le 4$ on $\mathcal I$, and
$|\zeta'| = (2m(j \pm \upsilon) + 1)^{-2} \le (m + 1)^{-2} \le \frac14$. The density $\omega(\theta) := 1/(1 - \theta^2)$ is
$\mathcal E$-invariant: summing first over $m$ and then over $j$,
\begin{gather*} \sum_{m \ge 1} \frac{\omega(\zeta)}{(2m + r)^2} = \sum_{m \ge 1} \frac{1}{(2m + r)^2 - 1} = \frac1{2(1 + r)}, \\
\frac{1}{2(1 + r)}\Bigl|\frac{dr}{d\upsilon}\Bigr| = \frac12\Bigl(\frac1{j \pm \upsilon} - \frac1{j + 1 \pm \upsilon}\Bigr), \end{gather*}
by telescoping, and the sums over $j \ge 1$ give $\frac12(\frac1{1 + \upsilon} + \frac1{1 - \upsilon}) = \omega(\upsilon)$ (the same
telescoping, and the same density, as for the even continued fraction map in the proof of Lemma~\ref{tree:ecf}). Let $\varrho$ be the
probability measure $\omega\,d\theta/(\frac12\log 3)$ on $\mathcal I$; as $1 \le \omega \le \frac43$ there, $\varrho$ is equivalent to Lebesgue measure
and $\log \omega$ is Lipschitz. So $\mathcal E$ is a $\varrho$-preserving Gibbs--Markov map with full branches (uniformly expanding, of bounded
distortion), and the process $(m_k)$, constant on the branches, is stationary, ergodic and continued-fraction mixing with exponentially
decreasing mixing coefficients \cite[\S0.3]{AN03}, \cite{AD01}. Statements that hold almost surely, or in probability, under $\varrho$ hold
for $\theta_0$ with any absolutely continuous law. The tail is
\[ \varrho(m \ge M) = \varrho\bigl(\theta \le \tfrac1{2M}\bigr) = \frac{1}{\log 3}\log\frac{2M + 1}{2M - 1} \sim \frac1{M \log 3}. \]
\end{proof}

\begin{proposition}[Counting by width and depth]\label{tree:laws}
% CLAIMS: [TG-COUNT], [TG-DEPTH]
% s1157 referee R7 (user: option 1): (i) leads with the walk statement, which is what the proof shows.
\begin{enumerate}
\item \textup{(By width.)} Let $\theta$ have an absolutely continuous law, and let $N_A(\varepsilon)$ be the number
of cells of $A(\theta)$ longer than $\varepsilon$ in the coordinate $v$. Then
\[ \frac{N_A(\varepsilon)}{L \log L} \to \frac4{\pi^2} \quad \text{in measure as } \varepsilon \to 0, \qquad L := \log(1/\varepsilon). \]
In particular, if $G$ is uniformly distributed in $(\frac12, 1)$, the number $N_\varepsilon(G)$ of cells inside $Z$ whose section at
$G$ is longer than $\varepsilon$ in $s$ satisfies the same law.
\item \textup{(By depth.)} If $G$ is uniformly distributed in $(\frac12, 1)$, the number $N_n(G)$ of cells $W(B)$ with $|W| \le n$
whose section at $G$ is a non-empty interval satisfies $N_n(G)/n \to \frac12$ in measure as $n \to \infty$.
\end{enumerate}
\end{proposition}
% [TG-COUNT]: PROVED + AUDITED (cf_width_laws.md §s665b; audits/s665b_audit.md) -- but the proof PRINTED below is the s1071
% induced-map route (general_triangles.md §s1071 (2)), audited separately (audits/s1071_audit_fibre_laws.md). [TG-DEPTH]: §s1071 (3).
% Keeper probes/s1071_fibre_laws.py (ALL_OK): branches, distortion, density, lambda, layers, transfer densities, rates, control.

\begin{proof}
(i) \emph{Reduction.} By Lemma~\ref{tree:zone} the sections are the cells of $A(\theta)$, $\theta = \{X\}$, in the coordinate
$v$, and an $s$-length is $1/X = 2(1 - G)$ times the $v$-length. So $N_\varepsilon(G) = N_A(\varepsilon X)$, with $N_A$ as in (i), lengths
taken in $v$. As $N_A$ is non-increasing, $N_A(K\varepsilon) \le
N_\varepsilon(G) \le N_A(\varepsilon)$ on the event $\{X \le K\}$, whose probability tends to $1$ as $K \to \infty$; and $\log(1/(K\varepsilon))
= L - \log K$. So it suffices to show that $N_A(\varepsilon)/(L\log L) \to 4/\pi^2$ in measure along deterministic $\varepsilon \to 0$,
for $\theta$ with an absolutely continuous law; we take $\theta$ irrational.

\emph{The rung map.} Lemma~\ref{tree:rungmap} applies, with \eqref{tree:rungsum} and the notation there.

\emph{The window.} On $\{m = \text{const}\}$, $1 - 2m\theta = \theta r$. Substituting $\theta = 1/(2m + r)$ gives $\omega\,d\theta
= dr/((2m + r - 1)(2m + r + 1))$, whose sum over $m \ge 1$ is $dr/(2(1 + r))$, $0 < r < 2$. So
\[ \tfrac12\log 3 \cdot \int -\log(1 - 2m\theta)\,d\varrho = \int_0^{1/2} \frac{-\log\theta}{1 - \theta^2}\,d\theta + \frac12\int_0^2
\frac{-\log r}{1 + r}\,dr. \]
With the antiderivatives $\log\theta\log(1 - \theta) + \mathrm{Li}_2(\theta)$ and $-\log\theta\log(1 + \theta) - \mathrm{Li}_2(-\theta)$ of
$-\log\theta/(1 \mp \theta)$, the first integral is $\frac12(\frac{\pi^2}{12} + \frac12\log^2 2 + \log 2\log\frac32 -
\mathrm{Li}_2(-\frac12))$; integrating by parts, the second is $-\log 2\log 3 - \mathrm{Li}_2(-2)$; and $\mathrm{Li}_2(-2) +
\mathrm{Li}_2(-\frac12) = -\frac{\pi^2}6 - \frac12\log^2 2$. The right side is $\pi^2/8$, so $\chi := \int -\log(1 -
2m\theta)\,d\varrho = \pi^2/(4\log 3)$, and by Birkhoff's theorem $-\log \varpi_k/k \to \chi$ almost surely.

\emph{The law.} Let $\Sigma_n := \sum_{k < n} m_k$. By the trimmed strong law of Aaronson and Nakada \cite[Thm.~1.1(ii)]{AN03} for a
continued-fraction mixing process with tail $\sim c/M$ (one term trimmed), $(\Sigma_n - \max_{k < n} m_k)/(n\log n) \to c = 1/\log 3$
almost surely, and $\max_{k < n} m_k/(n \log n) \to 0$ in measure by the tail and a union bound; so $\Sigma_n/(n\log n) \to 1/\log 3$ in
measure. Fix $\delta \in (0, \frac13)$ and put $n_\pm := \lfloor(1 \pm 2\delta)L/\chi\rfloor$, deterministic. By Birkhoff's theorem,
almost surely for all small $\varepsilon$: $\varpi_k < \varepsilon$ for $k \ge n_+$, and $\varpi_k \ge \varpi_{n_-} \ge \varepsilon^{1 -
\delta}$ for $k \le n_-$. A rung counted in \eqref{tree:rungsum} has $\varpi_k \ge 2\theta_k\varpi_k > \varepsilon$, so $N_A(\varepsilon) \le
\Sigma_{n_+}$. Every rung of step $k$ has length $2\theta_k\varpi_k \ge \varpi_k/(m_k + 1)$, which exceeds $\varepsilon$ for $k \le n_-$
unless $m_k + 1 > \varepsilon^{-\delta}$; the probability of that for some $k \le n_-$ is at most $n_-\,\varrho(m \ge \varepsilon^{-\delta} - 1)
= O(L\varepsilon^{\delta}) \to 0$. So $\Sigma_{n_-} \le N_A(\varepsilon) \le \Sigma_{n_+}$ off an event of probability tending to $0$, and
$n_\pm\log n_\pm \sim (1 \pm 2\delta)(L/\chi)\log L$. Letting $\delta \to 0$, $N_A(\varepsilon)/(L\log L)$ tends in measure to
$1/(\chi\log 3) = 4/\pi^2$. The normalization $\log 3$ cancels: under the unnormalized invariant measure $\omega\,d\theta$ the
tail of $m$ is $\sim 1/(2M)$ and the window contracts at the mean rate $\int -\log(1 - 2m\theta)\,\omega\,d\theta = \pi^2/8$, and the
constant is their ratio, $\frac12/\frac{\pi^2}8 = \frac4{\pi^2}$.

(ii) \emph{Descent.} Write $g$ for one step of the descent, $g(\hat\theta_k) = \hat\theta_{k+1}$, defined off a countable set. By
Lemma~\ref{tree:descent}, $W(B)$, which sweeps $W((0, 1))$, has a non-empty section at $G$ if and only if $W$ is the prefix of length
$j = |W|$ of the letters of the descent and $g^j(\hat\theta) \in (0, 1)$. So for each $j$
there is at most one such word, and one exactly when $g^j(\hat\theta) \in (0, 1)$: $N_n(G) = \#\{0 \le j \le n : g^j(\hat\theta) \in (0,
1)\}$. In $x := 2G - 1 = \hat\theta/(1 + \hat\theta)$ the descent is Romik's map \cite{Rom08}
\[ \mathcal R(x) = \frac{x}{1 - 2x} \ (0 \le x \le \tfrac13), \qquad \frac1x - 2 \ (\tfrac13 < x < \tfrac12), \qquad 2 - \frac1x \
(\tfrac12 \le x \le 1), \]
whose inverse branches are the three maps of the paragraph \emph{Romik's map} of Remark~\ref{tree:gamma}, and $(0, 1)$ becomes $(0, \frac12)$:
$N_n(G) = \#\{0 \le j \le n : \mathcal R^j(x) \in (0, \frac12)\}$. The measure $\mathfrak m := dx/(x(1 - x))$ is $\mathcal R$-invariant
and infinite, and $\mathcal R$ is ergodic: \cite[Thm.~3]{Rom08} proves this for Romik's map on the quarter circle, to which
$\mathcal R$ is conjugate by $x \mapsto ((1 - x^2)/(1 + x^2), 2x/(1 + x^2))$, which pulls Romik's invariant measure back to
$\sqrt2\,\mathfrak m$. The map appears earlier in \cite{AD99}.
% s1159 lit L8 (user, option 1): AD99 bib checked on Crossref (10.1017/s0143385799126592); cited for appearance only (not read).
% s1159 lit L9: conjugacy checked exactly, data/scratch/s1159 (inline): 3000/3000 random rationals, wrong-branch control 56/300;
% the measure: ds = 2dx/(1+x^2), (1-X)(1-Y) = 2x^2(1-x)^2/(1+x^2)^2.

\emph{Two rays.} Let $\mathcal A_1 := (0, \frac15)$, $\mathcal A_2 := (\frac34, 1)$ and $\mathcal Y := [\frac15, \frac34]$. One step
carries $\mathcal A_1$ into $(0, \frac13)$ and $\mathcal A_2$ into $(\frac23, 1)$, so an orbit passes between the rays only through
$\mathcal Y$; $\mathfrak m(\mathcal A_i) = \infty$ and $\mathfrak m(\mathcal Y) < \infty$. Almost every orbit enters $\mathcal Y$, so
$\mathcal R$ is conservative (Maharam's recurrence theorem). Let $\mathcal Y_k$ be the set of points that first enter $\mathcal Y$ at
time $k$. The points of $\mathcal A_1 \cap \mathcal Y_k$, $k \ge 1$, form $[\frac1{2k + 5}, \frac1{2k + 3})$, carried by $\mathcal R^k(x) =
x/(1 - 2kx)$ onto $[\frac15, \frac13)$; in $\bar x := 1 - x$, where $\mathcal R$ near $1$ is $\bar x \mapsto \bar x/(1 - \bar x)$ and
$\mathfrak m$ keeps its form, those of $\mathcal A_2 \cap \mathcal Y_k$ form $[\frac1{k + 4}, \frac1{k + 3})$, carried by $\bar x/(1 -
k\bar x)$ onto $[\frac14, \frac13)$. With $\widehat{\mathcal R}$ the transfer operator of $\mathfrak m$, the densities they carry into
$\mathcal Y$ are
\begin{gather*} \widehat{\mathcal R}^k \mathbf 1_{\mathcal Y_k \cap \mathcal A_1} = \frac{1 - x}{1 + (2k - 1)x} \ \text{on } [\tfrac15, \tfrac13), \\
\widehat{\mathcal R}^k \mathbf 1_{\mathcal Y_k \cap \mathcal A_2} = \frac{1 - \bar x}{1 + (k - 1)\bar x} \ \text{on } \bar x \in
[\tfrac14, \tfrac13). \end{gather*}
The wandering rates are $w_1(n) := \mathfrak m(\bigcup_{k < n} \mathcal Y_k \cap \mathcal A_1) = \log\frac{n + 1}2$ and $w_2(n) =
\log\frac{n + 2}3$, so $w(n) \sim 2\log n$ is slowly varying and $w_i(n)/w(n) \to \frac12$. Summing the densities over $k < n$ and
dividing by $w_i(n)$ gives, uniformly on $\mathcal Y$, the limits $(1 - x)/(2x)$ on $[\frac15, \frac13)$ and $(1 - \bar x)/\bar x$ on
$\bar x \in [\frac14, \frac13)$ (both of $\mathfrak m$-mass $1$); so these normalized sums form a strongly precompact family in
$L^1(\mathfrak m)$.

\emph{The limit.} These are the hypotheses of the arcsine law of Sera and Yano \cite[Thm.~2.7]{SY19} (for two rays Zweimüller's
\cite[Thm.~2.2]{Zw07}; for two indifferent fixed points the weak law goes back to Thaler \cite{Tha02}) with $\alpha = 1$ and $\beta = (\frac12, \frac12)$, for which the limit law is the constant $\beta$
\cite[Def.~2.5(2)]{SY19}: the fraction of the times $j \le n$ with $\mathcal R^j(x) \in \mathcal A_1$ tends to $\frac12$ in measure,
for $x$ with any absolutely continuous law. The times in $[\frac15, \frac12) \subset \mathcal Y$ are a fraction tending to $0$ almost
surely, as $\mathfrak m(\mathcal Y) < \infty$ \cite[Rem.~2.11]{SY19}. Since $x = 2G - 1$ is uniform, $N_n(G)/n \to \frac12$ in measure.
\end{proof}
% (i): general_triangles.md §s1071 (2) -- the induced-map route; it replaces §s665b (5)'s even-CF return-time input. Audit
% audits/s1071_audit_fibre_laws.md (62 rows: 0 F; G1 random threshold -> the {X <= K} sandwich; G2 random index -> deterministic
% n_+-; G3 law of theta_0 -> rho ~ Lebesgue; G4 log h Lipschitz; M5 notation renamed: E-cal, I-cal, zeta, varpi, chi, Sigma,
% varrho, frak m, A-cal, Y-cal, x-bar; all repaired here). The statement counts the cells inside Z, i.e. [TG-COUNT]'s first-pair
% partition minus the hole (at most one cell; no effect on the limit).
% (ii): the ray layers, transfer densities and rates are exact (keeper checks (i)-(m)); SY19 Cor. 2.12 (interval maps) is NOT used:
% it assumes alpha < 1 and an indifferent fixed point on every branch. Sources read: arXiv:1711.03260 (data/scratch/s1071/lit/sy.txt).

\begin{proposition}[Almost everywhere]\label{tree:ae}
% CLAIMS: [TG-COUNT-AE], [TG-DEPTH-AE], [TG-DEPTH-BOTH]
% s1159 referee R21 (user, option 1) -> s1160 (user: numbering free, tgt re-pointed): the a.e. behaviour, proved.
% Ledger: general_triangles.md §s1159 (i), audit audits/s1159_audit_count_ae.md (0 F, 0 GAP); §s1160b (ii), audit
% audits/s1160_audit_depth_ae.md (0 F, 0 GAP). Keepers probes/s1159_tg_count_ae.py, probes/s1160_romik_induced_onto.py.
The limits of Proposition~\ref{tree:laws} hold in measure only.
\begin{enumerate}
\item Let $\theta$ have an absolutely continuous law, and let $m^*(\varepsilon)$ be the largest number of rungs of one length that
one step of $\mathcal E$ contributes to $N_A(\varepsilon)$. Almost surely
\[ \frac{N_A(\varepsilon) - m^*(\varepsilon)}{L\log L} \to \frac4{\pi^2} \qquad \text{and} \qquad \limsup_{\varepsilon \to 0}
\frac{N_A(\varepsilon)}{L\log L} = \infty. \]
So no deterministic $b(\varepsilon)$ makes $N_A(\varepsilon)/b(\varepsilon)$ converge almost surely to a limit in $(0, \infty)$, and the
same holds for $N_\varepsilon(G)$ at almost every $G \in (\frac12, 1)$.
\item At almost every $G \in (\frac12, 1)$
\[ \liminf_{n \to \infty} \frac{N_n(G)}n = 0 \qquad \text{and} \qquad \limsup_{n \to \infty} \frac{N_n(G)}n = 1, \]
so $N_n(G)/n$ converges at almost no $G$.
\end{enumerate}
\end{proposition}
% s1164 referee C20 (user, option 1 after a first look, data/scratch/s1164/c20/): an illustration, the raw ratio only (the trimmed
% curve sits up to ~30% from 4/pi^2 at L <= 3000, Remark tree:rate). Keeper probes/s1164_tgIV_spikes_fig.py (control: the digit
% formula's blocks = the exact rung map's, 56 steps on the 3 theta; parity-swapped blocks fire).
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig_spikes.pdf}
\caption{An illustration of Proposition~\ref{tree:ae}(i): $N_A(e^{-L})/(L\log L)$ against $L$ for three $\theta$ drawn uniformly, computed
from their continued-fraction digits by the formula of Remark~\ref{tree:why}. One step of $\mathcal E$ contributes a block of $m$ rungs
of one length at once, so the ratio jumps, by $m/(L\log L)$, and then decays like $1/(L\log L)$; the block with the largest jump is
labelled. Such blocks keep coming, so no normalization converges almost surely; with the largest block removed the limit is $4/\pi^2$
(dashed), approached slowly (Remark~\ref{tree:rate}).}
\label{fig:spikes}
\end{figure}

\begin{proof}
(i) We use the notation of Lemma~\ref{tree:rungmap} and of the proof of Proposition~\ref{tree:laws}, with $c := 1/\log 3$, $\lambda_k := 2\theta_k\varpi_k$ the common
length of the $m_k$ rungs of step $k$, $C(\varepsilon) := \{k : \lambda_k > \varepsilon\}$ and $M_n := \max_{k < n} m_k$; so
$N_A(\varepsilon) = \sum_{k \in C(\varepsilon)} m_k$ and $m^*(\varepsilon) = \max_{k \in C(\varepsilon)} m_k$. As $\theta_k < \frac12$
and $2\theta_k(m_k + 1) > 1$, $\varpi_k/(m_k + 1) \le \lambda_k \le \varpi_k$.

\emph{Sandwich.} Fix $\delta \in (0, \frac13)$ and put $n_\pm := \lfloor(1 \pm 2\delta)L/\chi\rfloor$. By Birkhoff's theorem, almost
surely $e^{-(1 + \delta/2)\chi k} \le \varpi_k \le e^{-(1 - \delta/2)\chi k}$ for all large $k$; and as $\varrho(m \ge M) \sim
c/M$, the Borel--Cantelli lemma gives $m_k + 1 \le e^{\chi\delta k/2}$ for all large $k$, almost surely. So almost surely, for all
small $\varepsilon$: a step $k \ge n_+$ has $\lambda_k \le \varpi_k < \varepsilon$, and a step $k < n_-$ has $\lambda_k \ge e^{-(1 +
\delta)\chi k} > \varepsilon$ (for the finitely many small $k$, once $\varepsilon < \min_k \lambda_k$ over them); that is, $[0, n_-)
\subset C(\varepsilon) \subset [0, n_+)$.

\emph{Trimmed law.} Removing the largest term is monotone under inclusion: for $C \subset D$, $\sum_C m_k - \max_C m_k \le \sum_D m_k
- \max_D m_k$. So $\Sigma_{n_-} - M_{n_-} \le N_A(\varepsilon) - m^*(\varepsilon) \le \Sigma_{n_+} - M_{n_+}$ for all small
$\varepsilon$. By \cite[Thm.~1.1(ii)]{AN03}, $(\Sigma_n - M_n)/(n\log n) \to c$ almost surely, and $n_\pm\log n_\pm \sim (1 \pm
2\delta)(L/\chi)\log L$; letting $\delta \to 0$ along a sequence, $(N_A(\varepsilon) - m^*(\varepsilon))/(L\log L) \to c/\chi =
4/\pi^2$ almost surely.

\emph{Limsup.} $\mathcal E$ has full branches, is uniformly expanding and has bounded distortion, so its branch partition is
continued-fraction mixing in the sense of \cite[\S2]{ATZ05}: it is a full-branch Gibbs--Markov map, whose mixing coefficients tend to
$0$ \cite[\S0.3]{AN03}, \cite{AD01}, and whose full branches give the lower bound for every $n$ by bounded distortion. The function $m$
is measurable for this partition and $\int m\,d\varrho = \infty$, so \cite[Thm.~4]{ATZ05}, with $\varphi = \psi = m$, gives
$\limsup_n m_n/\Sigma_n = \infty$ almost surely. Given $K$, for infinitely many $n$ we have $m_n \ge K\Sigma_n$; put $L_n := \chi(n +
1)/(1 - 2\delta) + 1$. Then $n < n_-$ at $\varepsilon_n := e^{-L_n}$, so for large such $n$ the step $n$ is counted and
$N_A(\varepsilon_n) \ge m_n \ge K\Sigma_n \ge \frac{Kc}2\, n\log n$, while $L_n \log L_n \sim (\chi/(1 - 2\delta))\, n\log n$. As $K$
is arbitrary, the $\limsup$ is infinite.

\emph{Normalizations.} If $N_A/b \to \lambda \in (0, \infty)$ almost surely, then in measure, so by Proposition~\ref{tree:laws}(i) the
deterministic $b(\varepsilon)/(L\log L)$ converges in measure, hence converges, to $4/(\pi^2\lambda)$; then $N_A/(L\log L)$ converges
almost surely, against the $\limsup$. For $N_\varepsilon(G) = N_A(\varepsilon X)$ (proof of Proposition~\ref{tree:laws}), $X$ is fixed
for each $G$, which replaces $L$ by $L - \log X$, and $G \mapsto \theta = \{X\}$ pulls null sets back to null sets.

(ii) Romik's map has the orbit of period two $y := 2 - \sqrt3$, $z := 1/\sqrt3$: $\mathcal R(y) = y/(1 - 2y) = z$ and $\mathcal R(z) =
2 - 1/z = y$. Put $I_- := (0, y)$, $I_+ := (z, 1)$, $I_0 := [y, z] \supset [\frac13, \frac12]$. The first and third branches of $\mathcal R$
are increasing, so $\mathcal R(I_-) \subset I_- \cup I_0$ and $\mathcal R(I_+) \subset I_+ \cup I_0$: $I_0$ separates $I_-$ from $I_+$. Let $g_1(x) =
x/(1 + 2x)$, $g_2(x) = 1/(2 + x)$, $g_3(x) = 1/(2 - x)$ be the inverse branches of $\mathcal R$. Then $g_1$ maps $[y, z)$ into $I_-$
and $I_-$ into $I_-$, $g_3$ maps $(y, z]$ into $I_+$ and $I_+$ into $I_+$, and $g_2(I_0) \subset (\frac13, \frac12)$; the middle branch can enter
either ray, the first only $I_+$ and the third only $I_-$. So the first-return map $T_{I_0}$ has the inverse branches $g_2$ on $I_0$, $g_2g_1^k$
and $g_3g_1^k$ on $[y, z)$, and $g_2g_3^k$ and $g_1g_3^k$ on $(y, z]$, $k \ge 1$: every branch of $T_{I_0}$ is onto $I_0$ up to an end
point. It is uniformly expanding, $|T_{I_0}'| \ge \min_{I_0} |\mathcal R'| = 3$, as $|\mathcal R'| \ge 1$ on the rays. Its branches are
Möbius maps whose matrices
\[ \begin{psmallmatrix} 2k & 1 \\ 4k + 1 & 2 \end{psmallmatrix}, \ \begin{psmallmatrix} 2k & 1 \\ 4k - 1 & 2 \end{psmallmatrix}, \
\begin{psmallmatrix} -k & k + 1 \\ 1 - 3k & 3k + 2 \end{psmallmatrix}, \ \begin{psmallmatrix} 1 - k & k \\ 2 - 3k & 3k + 1 \end{psmallmatrix}, \
\begin{psmallmatrix} 0 & 1 \\ 1 & 2 \end{psmallmatrix} \]
(for $g_2g_1^k$, $g_3g_1^k$, $g_2g_3^k$, $g_1g_3^k$, $g_2$) have their poles at most $0$ or above $1$; so
$|T_{I_0}''|/T_{I_0}'^2 = |g''/g'| = 2/\operatorname{dist}(\cdot, \text{pole}) \le 2/y = 4 + 2\sqrt3$ on $I_0$, Adler's condition. Hence $T_{I_0}$,
which preserves the probability $\mathfrak m|_{I_0}/\mathfrak m(I_0)$, is a full-branch Gibbs--Markov map, and its branch partition is
continued-fraction mixing as in (i), with a finite mixing coefficient between adjacent blocks by bounded distortion.

Let $E_-$ be the union of the branches $g_2g_1^k(I_0)$, $g_3g_1^k(I_0)$, and $E_+$ that of $g_2g_3^k(I_0)$, $g_1g_3^k(I_0)$, $k \ge
1$. A point of a branch of index $k$ in $E_-$ (resp.\ $E_+$) spends the next $k$ steps in $I_- \subset (0, \frac12)$ (resp.\ $I_+ \subset
(\frac12, 1)$) and returns to $I_0$ at time $r = k + 1$. As $\mathcal R^{-1}(g_1^kI_0) = g_1^{k+1}I_0 \cup g_2g_1^kI_0 \cup g_3g_1^kI_0$,
the invariance of $\mathfrak m$ gives $\mathfrak m(E_- \cap \{r = k + 1\}) = \mathfrak m(g_1^kI_0) - \mathfrak m(g_1^{k+1}I_0)$, and
likewise for $E_+$ with $g_3$; from $g_1^k(x) = x/(1 + 2kx)$ and, in $\bar x = 1 - x$, $g_3^k(\bar x) = \bar x/(1 + k\bar x)$, both equal
\[ \log\Bigl(1 + \frac1{v(v + 2)}\Bigr) = \frac1{k^2} + O(k^{-3}), \qquad v := k + \tfrac{\sqrt3 - 1}2. \]
Let $\mu := \mathfrak m|_{I_0}/\mathfrak m(I_0)$, where $\mathfrak m(I_0) = \log(2 + \sqrt3)$, let $\phi_\pm := r\mathbf 1_{E_\pm}$, and
$L_f(t) := \int \min(f, t)\,d\mu$. Then $\int \phi_\pm\,d\mu = \infty$, $L_{\phi_\pm}(t) = c'\log t + O(1)$ and $L_r(t) = 2c'\log t + O(1)$,
$c' = 1/\log(2 + \sqrt3)$. So \cite[Thm.~4]{ATZ05}, applied to $T_{I_0}$ with $\varphi = \phi_-$ and $\psi = r$ (both measurable for the
branch partition, with $L_\psi = O(L_\varphi)$), gives $\limsup_n \phi_-(T_{I_0}^n x)/t_n = \infty$ for $\mu$-almost every $x$, where
$t_n$ is the $n$-th return time. Given $K$, for infinitely many $n$ the excursion after time $t_n$ stays in $(0, \frac12)$ for $k \ge Kt_n
- 1$ steps; at $n' = t_n + k$, $N_{n'}/n' \ge (Kt_n - 1)/((K + 1)t_n - 1)$, and $t_n \ge n \to \infty$. So $\limsup_n N_n/n = 1$
$\mu$-almost everywhere, hence almost everywhere on $(0, 1)$, as almost every orbit enters $I_0$ ($\mathcal R$ is conservative and
ergodic) and $\mathcal R$ is non-singular. With $\phi_+$ in place of $\phi_-$, $\limsup_n (n + 1 - N_n)/n = 1$ almost everywhere.
\end{proof}
% (ii): s1162 (queue s1161-b, user: yes): BOTH alternatives, via ATZ05 Thm 4 with phi = r 1_{E-} (replaces Thm 5(a), s1160).
% Ledger general_triangles.md §s1162; audit audits/s1162_audit_depth_both.md (34 rows, 0 F, 0 GAP, 6 TEXT repaired);
% keeper probes/s1162_romik_both_rays.py (ALL_OK; closed form re-checked to 1e-51 on both rays).
% ATZ05 Thm 2 itself needs two increasing full branches; Romik's middle branch decreases. ATZ's proof of Thm 2 uses the
% period-2 interval the same way. Exact checks: probes/s1160_romik_induced_onto.py (branches tile Y, disjoint; poles; control on
% [1/5, 3/4] fires); the audit's independent check: 3000/3000 points return along a listed branch.

The two constants $4/\pi^2$ of this paper, in Propositions~\ref{tree:tail}(iii) and~\ref{tree:laws}(i), have one source: the
mean of the width count is a sum over the cells, the same odd Farey sum as the closing-hit tail.

\begin{proposition}[The mean count]\label{tree:mean}
% CLAIMS: [TG-MEAN-COUNT]
% s1162 (queue s1161-a; user: new proposition, Rem 4.5 rewritten, the dilogarithm kept). Ledger general_triangles.md §s1162b;
% audit audits/s1162_audit_mean_count.md (36 rows, 0 F, 0 GAP, 12 TEXT repaired); keeper probes/s1162_mean_count.py (ALL_OK;
% check D, f-insensitivity, failed as registered on a pre-asymptotic window, fresh D' passed -- both recorded there).
Let $N_\varepsilon(G)$, $N_A(\varepsilon)$, $L$ and $\chi$ be as in Proposition~\ref{tree:laws} and its proof, $c := 1/\log 3$, and
$H^*(h)$ the sum of $1/q$ over $0 < q < h$ prime to $h$.
\begin{enumerate}
\item The mean of $N_\varepsilon(G)$ over $G$ uniformly distributed in $(\frac12, 1)$ is
\[ \sum_{\substack{3 \le h < 2/\varepsilon \\ h \text{ odd}}} \frac{H^*(h)}h\Bigl(1 - \frac{\varepsilon h}2\Bigr) = \frac2{\pi^2}L^2 + O(L). \]
\item If $\theta_0$ (Lemma~\ref{tree:rungmap}) has a Lipschitz density $f$ on $(0, \frac12)$, the mean of $N_A(\varepsilon)$ is
$\frac c{2\chi}L^2(1 + o(1))$, where the $o(1)$ depends on $f$ only through $\sup f$ and the Lipschitz constant of $f$.
\end{enumerate}
In particular $c/\chi = 4/\pi^2$: the value of $\chi$ in the proof of Proposition~\ref{tree:laws} follows from (i) and (ii), without
the dilogarithm.
\end{proposition}

\begin{proof}
(i) By Proposition~\ref{tree:areas}, a cell $W(B)$ inside $Z$ is two triangles on a vertical side of $s$-length $2/(h_0 + h_1) = 2/h$,
with apexes at the ends $W(1)$, $W(\frac32)$. The side lies over $W(\frac43)$, the mediant of the ends ($\frac43$ is the mediant of $1$
and $\frac32$, and $W$ is unimodular), whose denominator in $e$ is $h$; so the apexes lie at $G$-distances $1/(2hh_0)$ and $1/(2hh_1)$
from the side. The section at $G$ has $s$-length growing linearly from $0$ at an apex to $2/h$ at the side, so it is longer than
$\varepsilon$ on a set of $G$ of length $(1 - \varepsilon h/2)^+/(2h_0h_1)$. Sum over the cells by Proposition~\ref{tree:tail}(ii),
using $\sum 1/(q(h - q)) = H^*(h)/h$ over $0 < q < \frac h2$ prime to $h$, and multiply by the density $2$ of $G$. For the size,
$H^*(h) = (\varphi(h)/h)\log h + E(h)$ with $E$ bounded on average and $\sum_{h \le x,\ h \text{ odd}} \varphi(h)/h = \frac4{\pi^2}x +
O(\log x)$ (proof of Proposition~\ref{tree:tail}), so partial summation gives $\frac2{\pi^2}\log^2(2/\varepsilon) + O(L)$.

(ii) As $|\mathcal E'(\vartheta)| = (r\vartheta)^{-2} = (1 - 2m\vartheta)^{-2}$, $\varpi_k = |(\mathcal
E^k)'(\theta_0)|^{-1/2}$: the window is a derivative, and $2\chi$ is the Lyapunov exponent of $\mathcal E$. It is finite without
computing it: $-\log(1 - 2m\theta) = -\log\theta - \log r$, and the substitution in \emph{The window} of the proof of
Proposition~\ref{tree:laws} makes $-\log r$ integrable. Substituting $\theta_0 = \zeta(u)$ on the branch $\zeta$ of $\mathcal E^{-k}$
through which $\theta_k = u$ (all branches are full, Lemma~\ref{tree:rungmap}(ii)), \eqref{tree:rungsum} gives
\[ \int N_A(\varepsilon) f = \int_{\varepsilon/2}^{1/2} m(u) I(u)\,du, \]
where $I(u) := \sum_{k \ge 0}\sum_\zeta |\zeta'(u)|f(\zeta(u))\,[-\log|\zeta'(u)| < t_\varepsilon(u)]$ and $t_\varepsilon(u) := 2\log(2u/\varepsilon)$. Let $\rho := \omega/(\frac12\log 3)$ be the density of $\varrho$. For each $k$ and $u$ the
weights $p_{k,u}(\zeta) := |\zeta'(u)|\rho(\zeta(u))/\rho(u)$ form a probability; by the distortion bounds of
Lemma~\ref{tree:rungmap}(ii) and $1 \le \omega \le \frac43$ they are within a bounded factor of the $\varrho$-measures of the
corresponding cylinders, and $\log|\zeta'(u)|$ moves by a bounded amount with $u$, uniformly in $k$. As $-\log|\zeta'| \ge k\log 4$ and
$-\log|\zeta'|/k \to 2\chi$ in measure (Birkhoff's theorem), $p_{k,u}(|{-\log|\zeta'|}/k - 2\chi| > \delta) \to 0$ as $k \to
\infty$, uniformly in $u$. Moreover $\sum_\zeta |\zeta'(u)|f(\zeta(u)) = \rho(u)\,\widehat{\mathcal E}^k(f/\rho)(u)$, with
$\widehat{\mathcal E}$ the transfer operator of $\varrho$, and this tends to $\rho(u)$ exponentially fast, uniformly in $u$, at a rate
fixed by the Lipschitz norm of $f/\rho$: full-branch Gibbs--Markov maps have a spectral gap on Lipschitz functions \cite{AD01}.
Splitting the sum over $k$ at $k_0$ fixed and at $(1 \pm \delta)t_\varepsilon(u)/(2\chi)$ and letting $\delta \to 0$: for every $\eta > 0$ there
is $C_\eta$, depending on $f$ only through $\sup f$ and its Lipschitz constant, such that $|I(u) - \rho(u)t_\varepsilon(u)/(2\chi)| \le \eta t_\varepsilon(u) +
C_\eta$ for all $\varepsilon$ and $u$. With $m(u) = 1/(2u) + O(1)$, $\rho(u) = \rho(0) + O(u^2)$ and $\rho(0) = 2c$,
\[ \int N_A(\varepsilon) f = \frac{\rho(0)}{2\chi} \int_{\varepsilon/2}^{1/2} \log\frac{2u}\varepsilon\,\frac{du}u + o(L^2) =
\frac c{2\chi}L^2 + o(L^2). \]

For the last assertion let $G$ be uniform and condition on $n = \lfloor X\rfloor$, of probability $1/(n(n + 1))$: then $\theta = X -
n$ has a density proportional to $(n + \theta)^{-2}$, and $\theta_0$ one with $\sup$ and Lipschitz constant bounded in $n$; and
$N_\varepsilon(G) = N_A(\varepsilon X)$ with $\varepsilon n \le \varepsilon X \le \varepsilon(n + 1)$. As $N_A$ is non-increasing in the
threshold and $\sum_n \log^2(n + 1)/(n(n + 1)) < \infty$, (ii) makes the mean of $N_\varepsilon(G)$ equal to $\frac c{2\chi}L^2(1 +
o(1))$; by (i), $c/(2\chi) = 2/\pi^2$.
\end{proof}

\begin{remark}[Prior work, and the map $\mathcal E$]\label{tree:lawsrem}
% CLAIMS: [TG-COUNT](n), [TG-DEPTH](n), [TG-COUNT-AE](n), [TG-ODD-RUN]
% Ledger: [TG-ODD-RUN] general_triangles.md §s1160 (audit audits/s1160_audit_odd_run.md: 0 F, 0 GAP); rate §s1160c (MEASURED).
Indexed by the steps of $\mathcal E$ rather than by $\varepsilon$, the trimmed law of Proposition~\ref{tree:ae}(i) is Ralston's
\cite[\S5]{Ral14}: his map $g$, induced on $\{a_1 \ge 2\}$, is $\mathcal E$, and his $\rho(\Omega_n)$ is $\Sigma_n$
\cite[(4)]{Ral14}; Proposition~\ref{tree:ae}(i) adds the passage to the count truncated by width. For maps with two increasing full
branches the weak law of Proposition~\ref{tree:laws}(ii) has no strong version \cite[Thm.~2(a)]{ATZ05}, and both extremes occur when
the two indifferent fixed points have the same order \cite[Thm.~2(b)]{ATZ05}. Romik's middle branch decreases, but its fixed points
$0$ and $1$ are both quadratic ($x + 2x^2 + \cdots$ and $\bar x + \bar x^2 + \cdots$), and the proof of Proposition~\ref{tree:ae}(ii)
reaches the same conclusion on the interval spanned by an orbit of period two, as \cite[proof of Thm.~2]{ATZ05} does.
In the coordinate $x = 2G - 1$ the count of
Corollary~\ref{cor:fibrecount}(i) is the number of visits of the orbit of $x$ under Romik's map to $(0, \frac12)$, and its
continued-fraction formula can also be read off from the action of that map on continued-fraction digits
\cite[Prop.~2.2]{CDHK}. The $\frac12$ of Proposition~\ref{tree:laws}(ii) is a ratio of visits to two sets of infinite measure; it is not the $\frac12$ of
\cite[Thm.~5.2]{CDHK}, which compares two sets of finite measure. The width count grows faster than linearly in the number of steps of
$\mathcal E$ because the window shrinks by a bounded factor on average per step, while one step emits $m$ rungs and $m$ has a
non-integrable tail.
% s1157 referee R6 (user: option 2) with lit L2, L5 (audits/s1157_lit_TGTREE.md); the conceptual derivation of 4/pi^2 is below (s1160).
The map $\mathcal E$ is the descent of Proposition~\ref{tree:laws}(ii) accelerated: one step of $\mathcal E$ is a maximal run of $R^{-1}$, then the run of
$S^{-1}$ and, if a $T^{-1}$ follows, its flip ($T^{-1}$ is the flip followed by $R^{-1}$). So the two parts of Proposition~\ref{tree:laws} read one orbit: (ii) counts
its prefixes, and (i) its letters $R$ and $T$, one rung each, by the length of the window. $\mathcal E$ has the invariant density and
the tail of the even continued fraction map induced on $(0, \frac12)$ \cite{BS25}, but it is a different map.
% s1164 referee C5 (user, option 1): the maps of the paper gathered in one place.
The paper uses four maps of this kind: Romik's map, whose inverse branches are $S$, $R$, $T$ (Remark~\ref{tree:gamma}); $\mathcal E$, its
descent accelerated; the even continued fraction map $V$, a jump transformation of Romik's map (Remark~\ref{tree:gamma}), whose
integral gives the constant term (Lemma~\ref{tree:ecf}); and the Gauss map, through which Remark~\ref{tree:why} reads the count.
$\mathcal E$ and $V$ share the invariant density $1/(1 - t^2)$. The nearest count we
know is Haynes's \cite[Thm.~2]{Hay09}, of all Farey edges containing a point, truncated by height, which grows like $(12/\pi^2)
\log Q\log\log Q$ at height $Q$.
\end{remark}

\begin{remark}[Why $4/\pi^2$]\label{tree:why}
By Proposition~\ref{tree:mean}, both constants $4/\pi^2$ of this paper are $\lim_x \frac1x\sum_{h \le x,\ h \text{ odd}}
\varphi(h)/h = \frac12 \cdot \frac8{\pi^2}$, where $8/\pi^2 = \prod_{p \text{ odd}}(1 - p^{-2})$ is the density of coprime pairs of
odd integers. In Proposition~\ref{tree:tail}(iii) the sum enters through the areas, $\frac12\sum_{h > Q,\ h \text{ odd}}
H^*(h)/h^2$; in Proposition~\ref{tree:laws}(i) through the mean count, $\sum_{h < 2/\varepsilon,\ h \text{ odd}}
(H^*(h)/h)(1 - \varepsilon h/2)$, and the typical count $(c/\chi)L\log L$ has twice the coefficient of the mean $\frac c{2\chi}L^2$
(heuristically, a sum in the domain of a stable law of index $1$, truncated at $e^L$). The dilogarithm value of $\chi$ is thus a
Lévy-type constant read off from areas of cells.

A second reading compares with Haynes's count (Remark~\ref{tree:lawsrem}): the width count is its odd--odd part, cut by whole runs. Let $\theta = [0; a_1, a_2, \dots]$, let
$c_\kappa$ be the $\kappa$-th term of the sum in Corollary~\ref{cor:fibrecount}(i), and let $\kappa(0) < \kappa(1) < \cdots$ be the
indices with $c_\kappa > 0$. Then the $k$-th step of $\mathcal E$ emits $m_k = c_{\kappa(k)}$ rungs, of length $2\|q_{\kappa(k)}\theta\|$,
so that
\[ N_A(\varepsilon) = \sum_{\kappa \ge 0} c_\kappa\,\bigl[2\|q_\kappa\theta\| > \varepsilon\bigr]. \]
Indeed, the terms of Corollary~\ref{cor:fibrecount}(i) are emitted by an automaton on the parities $(q_{\kappa - 1}, q_\kappa) \bmod
2$: reading $a = a_{\kappa + 1}$, the state $(0, 1)$ emits $\lfloor a/2 \rfloor$ and passes to $(1, 0)$ or $(1, 1)$ as $a$ is even or
odd, the state $(1, 1)$ emits $\lceil a/2 \rceil$ and passes to $(1, 1)$ or $(1, 0)$, and $(1, 0)$ emits $0$ and passes to $(0, 1)$; so
$(1, 1)$ reading $a$ acts as $(0, 1)$ reading $a + 1$. On digits, $\mathcal E$ maps $[0; 2m + 1, a_2, \dots]$ to $[0; a_2 + 1, \dots]$
and $[0; 2m, a_2, a_3, \dots]$ to $[0; a_3, \dots]$, or to $[0; a_4 + 1, \dots]$ if $a_3 = 1$, emitting $m$, and the flip maps $[0; 1,
a_2, \dots]$ to $[0; a_2 + 1, \dots]$. An induction on $k$ gives $m_k = c_{\kappa(k)}$, and, with $\kappa = \kappa(k)$ and $x$ the
$\kappa$-th iterate of $\theta$ under the Gauss map, $\theta_k = x$ and $\varpi_k = |q_{\kappa - 1}\theta - p_{\kappa - 1}|$ in the state
$(0, 1)$, $\theta_k = x/(1 + x)$ and $\varpi_k = |q_{\kappa - 1}\theta - p_{\kappa - 1}| + |q_\kappa\theta - p_\kappa|$ in the state
$(1, 1)$; in both, $\theta_k\varpi_k = |q_\kappa\theta - p_\kappa| = \|q_\kappa\theta\|$. As $1 < 2\|q_\kappa\theta\|\,q_{\kappa + 1} \le
2$, the cut is at $q_{\kappa + 1} \asymp 1/\varepsilon$. A run with $q_\kappa$ odd contributes about half of its digit, and $q_\kappa$
is odd in two of the three parity classes of $(q_{\kappa - 1}, q_\kappa)$, which share the Gauss orbit of a typical $\theta$
equally; set against Haynes's count of all edges, this suggests $4/\pi^2 = \frac12 \cdot \frac23 \cdot \frac{12}{\pi^2}$. (A proof
along these lines needs a trimmed law on the parity extension of the Gauss map; the proof of Proposition~\ref{tree:laws} goes through
$\mathcal E$ instead.) Compare \cite[Thm.~5.3]{KLL22}, which converts regular continued fractions into the odd--odd continued fraction
run by run in the same way.
\end{remark}

\begin{remark}[The rate, a measurement]\label{tree:rate}
The proofs give no rate. The display in Remark~\ref{tree:why} makes $N_A$ cheap to compute far out: for $400$ uniformly distributed
$\theta$ and $L = 50, 200, 800, 3200$, the relative error $r := N_A(e^{-L})/(\frac4{\pi^2}L\log L) - 1$ has $r\log L$ with median about
$0.55$ and interquartile range about $4$ at every $L$, while the median of $|r|$ falls from $0.33$ to $0.19$; so, numerically, the relative error is
of order $1/\log L$ in measure, as for sums in the domain of attraction of a stable law of index $1$ \cite{AD01}. Whether it is of that order is open.
\end{remark}
% Rate: general_triangles.md §s1160c (MEASURED; probes/s1160_tg_count_rate.py, control 12/pi^2 fires). KLL22 Thm 5.3 read s1160
% (arXiv 2002.06310): same kind of run conversion, different map.
% [LIT-064] ↓s1070 (f): Cor 1's formula is derivable from CDHK Prop. 2.2 -- cited here.

\section{The panel group}\label{sec:group}
% s1164 referee C14 (user, option 1; R15 and B18 kept the section): what a reader gains, said first.
The renormalizations of the panel met so far, the strip map and the maps of \cite{TGIII} between and within scales, read in the
tree's coordinate $X - 1$, generate
the tree's own group $\Gamma_0(2)$ (Remark~\ref{tree:gamma}), and the strip map becomes the letter $S$
(Proposition~\ref{prop:group}(iii)). So the parameter maps of the series and the tree share one group, though the group does not act
on cells (the end of this section).

\begin{proposition}[The panel group]\label{prop:group}
% CLAIMS: [PANEL-GROUP](n), [PANEL-GROUP-TREE]
Three renormalizations of the panel act on $G$ by Möbius maps: the strip map $S$, by $\mathsf S := \begin{psmallmatrix} -1 & 2 \\ -2
& 3 \end{psmallmatrix}$; the scale maps $\xi \mapsto \xi + 2K + 6$ $(K \ge -1)$, which carry the bottom strip of scale $K$ to that of
scale $K + 1$ \cite[Thm.~3.1]{TGIII}, by $\mathsf L^{2K+6}$, $\mathsf L := \begin{psmallmatrix} 1 & 0 \\ 2 & 1 \end{psmallmatrix}$; and
the renormalizations of scale $-1$ \cite[Prop.~4.1]{TGIII}, indexed by $c_1 \ge 1$ and $c_2 \in \{4, 8, 12, \dots\}$, by
\[ \mathsf N_{c_1, c_2} := \begin{pmatrix} 1 + c_1c_2 + 2c_1 & \frac{c_2}4 - \frac{c_1c_2}2 - c_1 \\ 4c_1 & 1 - 2c_1
\end{pmatrix}. \]
\begin{enumerate}
\item In $PSL_2(\Z)$ these generate $\Gamma_0(2)$, of index $3$; already $\mathsf S$, $\mathsf N_{1,4}$ and $\mathsf N_{1,8}$
generate it.
\item The $\mathsf N_{c_1, c_2}$ alone generate $\Gamma_0(4)$, of index $6$; already $\mathsf N_{1,4}$, $\mathsf N_{1,8}$ and
$\mathsf N_{1,12}$ generate it.
\item The change of coordinate $G \mapsto X - 1 = 1/(2(1 - G)) - 1$ of Theorem~\ref{thm:tree}(ii) carries this $\Gamma_0(2)$
onto the $\Gamma_0(2)$ of Remark~\ref{tree:gamma}, acting on $X - 1$. It carries $\mathsf S$ to the letter $S$, $X \mapsto X + 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $\mathsf U := \begin{psmallmatrix} 1 & 1 \\ 0 & 1 \end{psmallmatrix}$, the parabolic map fixing $G = \infty$.
(i) The lower-left entries of $\mathsf S$, $\mathsf L^{2K+6}$ and $\mathsf N_{c_1, c_2}$ are $-2$, $2(2K + 6)$ and $4c_1$, all
even, so the group lies in $\Gamma_0(2)$. Conversely, in $PSL_2(\Z)$,
\[ \mathsf U = \mathsf N_{1,8}\,\mathsf N_{1,4}^{-1}, \qquad \mathsf L = \mathsf N_{1,4}^{-1}\,\mathsf S^{-1}, \]
and $\langle \mathsf U, \mathsf L\rangle = \Gamma_0(2)$ by descent: let $\begin{psmallmatrix} a & b \\ c & d\end{psmallmatrix} \in
\Gamma_0(2)$ with $c \ne 0$, so that $c$ is even and $a$ odd. Left multiplication by a power of $\mathsf U$ replaces $a$ by $a + kc$,
so we may take $|a| \le |c|/2$; equality forces $c = \pm 2a$, hence $a = \pm1$, $c = \pm 2$, and then $\mathsf L^{\mp1}$ makes $c =
0$. Left multiplication by $\mathsf L^m$ replaces $c$ by $c + 2ma$, so we may take $|c'| \le |a|$, and the inequality is strict
because $c'$ is even and $a$ odd. So $|c|$ strictly decreases, and we reach $c = 0$, i.e.\ $\pm\mathsf U^b$. The index of
$\Gamma_0(N)$ in $PSL_2(\Z)$ is $N\prod_{p \mid N}(1 + 1/p)$, which is $3$ for $N = 2$ and $6$ for $N = 4$.

(ii) Every $\mathsf N_{c_1, c_2}$ has lower-left entry $4c_1$, so the group lies in $\Gamma_0(4)$. Conversely
\[ \mathsf U = \mathsf N_{1,8}\,\mathsf N_{1,4}^{-1}, \qquad \mathsf L^2 = \mathsf N_{1,4}^{-1}\,\mathsf N_{1,12}\,\mathsf
N_{1,4}^{-1}, \]
and the same descent with $\mathsf L^2$ shows $\langle \mathsf U, \mathsf L^2\rangle = \Gamma_0(4)$: now $c \equiv 0 \pmod 4$ and
$a$ is odd, so $|a| = |c|/2$ is impossible and $|a| < |c|/2$ after the first step; $\mathsf L^{2m}$ replaces $c$ by $c + 4ma$, and
$|c'| = 2|a|$ would make $c' \equiv 2 \pmod 4$, so $|c'| < 2|a| < |c|$.

(iii) $X = 1/(2(1 - G))$ is the Möbius map of $P := \begin{psmallmatrix} 0 & 1 \\ -2 & 2 \end{psmallmatrix}$. For
$\begin{psmallmatrix} a & b \\ 2c & d \end{psmallmatrix} \in \Gamma_0(2)$,
\begin{gather*} P \begin{pmatrix} a & b \\ 2c & d \end{pmatrix} P^{-1} = \begin{pmatrix} d + 2c & -c \\ 2(d + 2c - a - b) & a - 2c
\end{pmatrix}, \\ P^{-1} \begin{pmatrix} a & b \\ 2c & d \end{pmatrix} P = \begin{pmatrix} d - 2b & a + 2b - c - d \\ -2b & a +
2b \end{pmatrix}, \end{gather*}
both integral with even lower-left entry; so conjugation by $P$ maps $\Gamma_0(2)$ onto itself. The shift $X \mapsto X - 1$ is
$\mathsf U^{-1} \in \Gamma_0(2)$, so the same holds in $X - 1$. Finally $P\mathsf S P^{-1} = \mathsf U$.
\end{proof}

% s1158 referee R15 (user, option 1): proved and open separated.
The renormalization maps carry the staying cells of their domains to cells \cite[Prop.~4.1(S)]{TGIII}, and so does the strip map on
the staying zone (Theorem~\ref{thm:tree}). For the scale maps, whose action on $s$ we read off the cells, this is open; it holds on
every staying cell of the bottom strips with $\ell \le 60$ that we tested, a measurement. The group does not carry cells to cells: off their domains the maps do not carry
cells to cells (the strip map carries none of $663$ band cells to a cell). Nor is it the class of charts of \cite[Thm.~1]{TGV},
which are affine maps in the tree's panel coordinates.

\section*{Use of AI}
% Same wording as T_G I (s1064, referee R11).
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The author takes responsibility for its content.

% s1157 numbering: I tg1, II tgr, III tg1b, IV tgtree (this paper), V tg2, VI tg2s.


\begin{thebibliography}{99}
\bibitem{AD99} J.~Aaronson, M.~Denker, \emph{The Poincar\'e series of $\mathbb C \setminus \mathbb Z$}, Ergodic Theory Dynam.\
Systems \textbf{19} (1999), 1--20.
\bibitem{AD01} J.~Aaronson, M.~Denker, \emph{Local limit theorems for partial sums of stationary sequences generated by
Gibbs--Markov maps}, Stoch.\ Dyn.\ \textbf{1} (2001), 193--237.
\bibitem{AK26} J.~Boorstein, \emph{The symmetric start of the Aaronson--Keane walk: a continued-fraction rule}, Hexagon,
hexagon:2612.01279 (2026). % tex/ak (s1095); s1099: deposited
\bibitem{AN03} J.~Aaronson, H.~Nakada, \emph{Trimmed sums for non-negative, mixing stationary processes}, Stochastic Process.\ Appl.\
\textbf{104} (2003), 173--192.
\bibitem{ATZ05} J.~Aaronson, M.~Thaler, R.~Zweim\"uller, \emph{Occupation times of sets of infinite measure for ergodic
transformations}, Ergodic Theory Dynam.\ Systems \textbf{25} (2005), 959--976.
\bibitem{AK} J.~Aaronson, M.~Keane, \emph{The visits to zero of some deterministic random walks}, Proc.\ London Math.\ Soc.\ (3)
\textbf{44} (1982), 535--553.
\bibitem{Bar63} F.~J.~M.~Barning, \emph{Over pythagorese en bijna-pythagorese driehoeken en een generatieproces met behulp van
unimodulaire matrices}, Math.\ Centrum Amsterdam Afd.\ Zuivere Wisk.\ ZW-011 (1963).
\bibitem{Ber34} B.~Berggren, \emph{Pytagoreiska trianglar}, Tidskr.\ Elem.\ Mat.\ Fys.\ Kemi 17 (1934) 129--139.
\bibitem{BS25} C.~Bonanno, T.~I.~Schindler, \emph{Almost sure limit theorems with applications to non-regular continued
fraction algorithms}, Stochastic Process.\ Appl.\ \textbf{183} (2025), 104573.
\bibitem{CDHK} Y.~Chen, K.~Dajani, Y.~Hu, C.~Kraaikamp, \emph{A ``strange'' continued fraction associated with the Romik
map}, arXiv:2605.21098 (2026).
\bibitem{FPC} J.~Boorstein, \emph{Non-degenerate finite points of a limit map lift to irrational right triangles with finitely many
perpendicular beams}, Hexagon, hexagon:2612.01796 (2026). % s1081: FA' correspondence half (tex/beamcorr)
\bibitem{Hal70} A.~Hall, \emph{Genealogy of Pythagorean triads}, Math.\ Gaz.\ 54 (1970) 377--379.
\bibitem{Hay09} A.~K.~Haynes, \emph{Intermediate convergents and a metric theorem of Khinchin}, Bull.\ Lond.\ Math.\ Soc.\
\textbf{41} (2009), 396--410.
\bibitem{KL96} C.~Kraaikamp, A.~Lopes, \emph{The theta group and the continued fraction expansion with even partial quotients},
Geom.\ Dedicata \textbf{59} (1996), 293--333.
\bibitem{KLL22} D.~H.~Kim, S.~B.~Lee, L.~Liao, \emph{Odd-odd continued fraction algorithm}, Monatsh.\ Math.\ 198 (2022)
323--344.
\bibitem{Ral} D.~Ralston, \emph{Substitutions and $\frac12$-discrepancy of $\{n\theta + x\}$}, Acta Arith.\ \textbf{154}
(2012), 1--28.
% TGS numbers cited (s1067 compile): Def 2.1, Thm 2.10(iv), Thm 5.3, 5.3(i), 5.3(iii), Cor 1 -- recheck at deposit.
\bibitem{Ral14} D.~Ralston, \emph{Generic $\frac12$-discrepancy of $\{n\theta + x\}$}, New York J.\ Math.\ \textbf{20} (2014)
195--208.
\bibitem{Rom08} D.~Romik, \emph{The dynamics of Pythagorean triples}, Trans.\ Amer.\ Math.\ Soc.\ 360 (2008) 6045--6064.
\bibitem{SY19} T.~Sera, K.~Yano, \emph{Multiray generalization of the arcsine laws for occupation times of infinite ergodic
transformations}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{372} (2019), 3191--3209.
\bibitem{SW16} I.~Short, M.~Walker, \emph{Even-integer continued fractions and the Farey tree}, in: Symmetries in Graphs,
Maps, and Polytopes, Springer Proc.\ Math.\ Stat.\ 159 (2016) 287--300.
\bibitem{Tha02} M.~Thaler, \emph{A limit theorem for sojourns near indifferent fixed points of one-dimensional maps}, Ergodic
Theory Dynam.\ Systems \textbf{22} (2002), 1289--1312.
\bibitem{Zw07} R.~Zweim\"uller, \emph{Infinite measure preserving transformations with compact first regeneration}, J.\ Anal.\
Math.\ \textbf{103} (2007), 93--131.
\bibitem{TGI} J.~Boorstein, \emph{The limit map of perpendicular beams in right triangles I: the integer atlas and the finite points}, Hexagon,
hexagon:2612.01405 (2026).
\bibitem{TGII} J.~Boorstein, \emph{The limit map of perpendicular beams in right triangles II: rooms and the Aaronson--Keane walk}, Hexagon,
hexagon:2612.01406 (2026).
\bibitem{TGIII} J.~Boorstein, \emph{The limit map of perpendicular beams in right triangles III: one continued-fraction rule for the staying finite points on the bottom strip of every scale}, Hexagon,
hexagon:2612.01407 (2026).
\bibitem{TGT} J.~Boorstein, \emph{Perpendicular beams in right triangles at a fixed angle}, in preparation. % tex/tgt (s1158, R8)
\bibitem{TGV} J.~Boorstein, \emph{The limit map of perpendicular beams in right triangles V: the parameter atlas, read in one
Farey tree}, preprint (2026). % tex/tg2 (s1157: the old T_G IV less its Section 2)
\bibitem{TGVI} J.~Boorstein, \emph{The limit map of perpendicular beams in right triangles VI: where the words follow the even
continued fraction}, preprint (2026). % tex/tg2s
\end{thebibliography}
\end{document}